\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Prime factors of quadratic values beyond the four-thirds power},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cS}{\mathcal S}
\newcommand{\cR}{\mathcal R}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cD}{\mathcal D}
\newcommand{\pp}{P^{+}}

\newcommand{\htF}{\mathcal H}

\newcommand{\cV}{\mathcal V}
\newcommand{\cG}{\mathcal G}

\newcommand{\asw}{\mathrel{\asymp_{\!o}}}
\newcommand{\Lp}{\log^+}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\proj}{\mathbb P}
\newcommand{\sm}{\mathord\sim}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Prime factors of quadratic values\\[3pt]
beyond the four-thirds power\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $F$ be an integral quadratic irreducible over $\mathbb Q$.
For more than one integer in a thousand in $(X,2X]$,
the largest prime factor of $F(n)$ exceeds $n^{1.35}$.
We obtain positive proportions up to exponent $1.35047$.
For some $\delta>0$ these bounds hold simultaneously for
all $F$ of height at most $X^\delta$, in every interval
of length at least $X^{1-\delta}$ within the dyadic interval,
and in each residue class to any modulus at most $X^\delta$.
They also hold as proportions among squarefree values
when the progression has no fixed prime-square divisor.

Fewer than $82.34\%$ of the indices introduce a new
prime, with the same uniformity. We show how this
uniform upper bound is related to the exclusion of
Landau--Siegel zeros proved by OpenAI. The proof combines the sieve and divisor
switch of Wu and Peng with estimates for short arcs
and an extended inclusion--exclusion on prime factors.
A positive weight permits a comparison with ordinary
integers even in the presence of a real exceptional zero.
The numerical bounds use integer arithmetic.
\end{abstract}
\tableofcontents
\clearpage
\section{How far can the large factor go?}\label{sec:question}

Write $n^2+1=mp$ with $p$ prime. When is $p$ larger than
$m^2$? This forces $p^3>(n^2+1)^2$, hence $p>n^{4/3}$.
Conversely if $p>n^{4/3}$, then
\[
   m^2-p=\frac{(n^2+1)^2-p^3}{p^2}<\frac{2n^2+1}{n^{8/3}}<1
\]
for large $n$. Equality $m^2=p$ is impossible.
We ask how often this happens, and whether one can
leave a power margin in the inequality.

Write $\pp(m)$ for the greatest prime factor of $|m|$,
with $\pp(\pm1)=1$. Let
\[
 F(x)=Ax^2+Bx+C_0\in\Z[x],\quad \Delta=B^2-4AC_0
          \text{ nonsquare},\quad
 \htF(F)=\max(|A|,|B|,|C_0|).
\]
We take $A>0$ after a possible change of sign.
For a nonempty finite set $\mathcal N$ of positive
integers put
\[
 D_F(\mathcal N,v)=
     \frac{\#\{n\in\mathcal N:\pp(F(n))>n^v\}}{|\mathcal N|}.
\]
Given $\delta>0$ consider
\begin{equation}\label{eq:scope}
\begin{gathered}
 I\subset (T,2T]\ \text{an interval},\quad
 |I|\ge T^{1-\delta},\quad 1\le q\le T^\delta,\quad c\bmod q,\\
 \mathcal N=\{n\in I\cap\Z:n\equiv c\bmod q\},\qquad
                       \htF(F)\le T^\delta .
\end{gathered}
\end{equation}
There is no coprimality condition on $c$.

\begin{thm}\label{th:main}
For some $\delta>0$ and all sufficiently large $T$,
uniformly under \eqref{eq:scope} and for $5/4\le v\le1.35047$,
\begin{equation}\label{eq:main}
 D_F(\mathcal N,v)>
  0.2378-(v-5/4)-\frac34\log(1+2(v-5/4)).
\end{equation}
In particular the following are strict lower bounds.
\[
 \begin{array}{c|ccccc}
 v&4/3&1.34571537&1.35&1.35045&1.35047\\
 \hline
 \text{proportion}&1/26&1/100&1/1000&1/22\,000&1/1\,000\,000
 \end{array}
\]
\end{thm}

For instance, take any odd prime $q\le T^\delta$ with
$q\equiv1\bmod4$, and choose either root $c$ of $-1$
modulo $q$. More than one in a thousand of the indices
in that class have
\[
        n^2+1=qmp,\quad p>n^{1.35}\ \text{prime},\quad
                              m\le 2n^{0.65}/q .
\]
This need not put a prime value in the sequence.
Even on the squarefree values it leaves the sign of
$\mu(m)$ undetermined.

\subsect{New primes}
Call $p\mid F(n)$ primitive at $n$ if it divides none of
$F(1),\ldots,F(n-1)$. Write $R_F(\mathcal N)$ for the
proportion of indices $n\in\mathcal N$ with such a prime.
The test for being new is made against the whole sequence.
For $n^2+1$ and $n>1$ it is equivalent to
$\pp(n^2+1)>2n$. At an odd prime the two positive roots
sum to the prime, and the smaller root is the first
occurrence. The prime 2 has occurred at $1$.

\begin{thm}\label{th:prim}
There is a $\delta>0$ such that, for all sufficiently
large $T$, one has $R_F(\mathcal N)<0.8234$ uniformly
under \eqref{eq:scope}.
In particular for each fixed $F$,
$\limsup_{x\to\infty}R_F([1,x]\cap\Z)<0.8234$.
\end{thm}

\begin{cor}\label{cor:squarefree}
In both theorems one may replace $\mathcal N$ by its subset
of indices with squarefree $F(n)$, possibly decreasing
$\delta$, provided no prime square divides $F(qj+c)$
for every $j\in\Z$. This subset is then nonempty for
all sufficiently large $T$ in the stated ranges.
\end{cor}

The two uniform conclusions use different information about
primes. Our proof of Theorem~\ref{th:main} allows a real
exceptional zero. To explain the input needed for
Theorem~\ref{th:prim}, we give the following equivalence.
For a quadratic field of fundamental discriminant $D$ write
$\chi_D$ for its primitive quadratic character.

\begin{thm}\label{th:zero}
The following are equivalent.
\begin{enumerate}
\item There is an absolute $c_1>0$ such that
$(1-\beta)\log|D|\ge c_1$ for every $D$ as above
and every real zero $0<\beta<1$ of $L(s,\chi_D)$.
\item The bound $R_F(\mathcal N)<0.8234$ holds
under \eqref{eq:scope} for some $\delta>0$ and all
sufficiently large $T$.
\item For some $\delta,\epsilon>0$ and all large $T$,
the proportion of $T<n\le2T$ carrying a primitive prime
for $n^2-D$ is at most $1-\epsilon$, uniformly for
$|D|\le T^\delta$ as above.
\end{enumerate}
\end{thm}

Assertion~1 is Theorem~1 of OpenAI \cite{OAI} for these
characters. See Banks \cite[Theorem~1.1]{Banks}
for a treatment of their proof with explicit constants. We only use the
existence of an absolute constant. We give both directions
of the comparison without using this result, and then
apply it to deduce Theorem~\ref{th:prim}. With a fixed
field the classical prime number theorem for fixed
moduli suffices. The last implication is quite direct.
If assertion~1 failed, there would be dyadic
intervals with $|D|=T^{o(1)}$ on which
$\pp(n^2-D)>n^{2-\epsilon}$ for a proportion tending
to one, for each fixed $\epsilon>0$.

\subsect{Where the gain comes from}

For the moment fix $F$. The product of $F(n)$ for
$X<n\le 2X$ has logarithm
$(2+o(1))X\log X$. The primes up to $X$ account for half
of this, to leading order. For the other half we need to
bound from above the contribution of primes around
$K=X^\alpha$, for a succession of $\alpha>1$.
This is a sieve on the divisors $k$ of $F(n)$.
There are good estimates when $k$ has a divisor of size
between $X^a$ and $X^b$, where, in the basic range and up to small margins,
\[
             a=\alpha-1,\qquad b=(2-\alpha)/3 .
\]
In the range $1<\alpha<5/4$ this leaves a question about
integers with a gap in their list of divisors.

As an example take $\alpha=1.20$, so $a=0.20$ and
$b=0.26\overline6$. Consider a product of three distinct
primes with exponents close to $0.14,0.16,0.90$ in base $X$.
It has the gap. It also has two small prime factors whose
product lies above the gap. Thus
\[
              V(k)=\sum_{\substack{d\mid k\\d<X^a}}\mu(d)
                   =1-1-1=-1.
\]
A square $V^2$ would charge this configuration in full.
The first version \cite{Triangle} uses $V(V+1)/2$. It vanishes here, vanishes when $V=0$,
equals one on primes and is nonnegative because $V$ is
an integer. We can also subtract $V$ times a weighted count
of prime factors above $X^b$. This buys a saving, for instance,
on products with exponents $0.29,0.91$. Marking the prime
at $0.29$ also costs its weight on products with exponents
$0.14,0.16,0.29,0.61$, since $V=-1$ there.

Two further observations are useful. First, a negative term of inclusion--exclusion should only
be kept if we can afford all the positive terms that
immediately follow it. Second, an estimate
for an unrestricted cofactor can be sharpened by
excluding the prime factors that would close the gap.
For example a prescribed prime of exponent $z<a$
prevents any other prime from having exponent between
$a-z$ and $b-z$. We use this restriction twice for
certain triples.

We start the inclusion--exclusion at a marked divisor.
The role of the two consecutive zeros appears already
in the first three degrees of the expansion. We test
the subsequent terms by assigning a list of exponents,
with one entry repeated, to two groups of bounded sum.
Extending the list to six entries has a computational
cost. Dividing by $a$ makes the permissible values of
the remaining parameter a single interval, which can
be integrated out before the computation.

\subsect{Earlier work}
For the greatest prime factor problem see Hooley
\cite{Hoo} for quadratics and Deshouillers and Iwaniec
\cite{DI} for $n^2+1$. For $n^2-D$ with $D$ a fixed nonsquare
integer, de la Bret\`eche and Drappeau \cite[Theorem~1.2]{BD}
obtained $1.2182$. Merikoski \cite{M} obtained $1.279$
for $n^2+1$ and $1.312$ under Selberg's eigenvalue conjecture.
Pascadi \cite{P} obtained $1.3$ unconditionally.
Grimmelt and Merikoski \cite[Theorem~1.1]{GQ} reached
$1.312$ unconditionally for $n^2+1$. Their result for
$An^2+h$ also treats varying coefficients subject to
hypotheses on $A,h$ and local densities. They allow a squarefree $h$ up to
$X^{1+\epsilon}$ in that setting. Runbo Li \cite[Theorem~1.1]{RL}
gives $1.317$ for $n^2+1$. JinWen Li \cite{JL} gives $1.323$ by recursive
Buchstab switching with specified analytic and transfer
inputs. See also the Lean project \cite{LeanLi}.
The withdrawn note of Niedbala Giraudin
\cite[Theorems~6 and~8]{NG} considered quadratics with
a linear term under restrictions on the leading coefficient
and discriminant. One of its examples is
$2(T_m+k)=m^2+m+2k$, where $T_m=m(m+1)/2$.
Theorem~\ref{th:main} gives \eqref{eq:main} for $T_m+k$
for each fixed positive integer $k$, including when
$8k-1$ has a square factor. Multiplication by two
does not change the large prime in question.

Wu and Peng \cite[Theorem~1]{WP} obtained $1.34571537$
for $n^2+1$ with lower dyadic density greater than
$1.79\cdot10^{-8}$. Their preprint predates
\cite{Triangle}, where the comparison was missing.
The exponent in \cite{Triangle} was $1.335$, for fixed
irreducible quadratics. I thank Runbo Li for his survey
\cite[\S5.1]{Survey}, which prompted the comparison
with \cite{WP}.

The divisor switch at $5/4$, its resulting integral,
the use of prescribed factors in the sieve, the marks
on large primes, the test on triples in the gap and
the subtraction from the Rosser sieve below $5/4$
all follow Wu and Peng
\cite[Proposition~3.2 and \S\S4--6]{WP}.
We derive the comparisons for the polynomials in
\eqref{eq:scope}. Our changes to the estimates include
a larger range for each of the two arithmetic inputs
near $\alpha=1$, the continuation beyond the fourth
degree and the restrictions on cofactors described above.
For the earlier ranges we use the Farey decomposition
of \cite{Neighbors} and the frequency moments of
\cite{Arcs}, with a change of moment within one cut.
We include a proof of the required estimates.

For comparison, divide the logarithmic contribution of
$X<p\le X^{5/4}$ by $X\log X$. For $n^2+1$ the successive
upper bounds for the limit superior are
\[
 \begin{array}{c|c|c}
 \text{Wu and Peng \cite[\S6]{WP}}&
      \text{first version \cite{Triangle}}&
                   \text{this paper}\\ \hline
 0.545836893&0.56014&0.5244 .
 \end{array}
\]
The first version used a different estimate above $5/4$.
Here and in \cite{WP} the same estimate on that part
leaves the comparison up to $5/4$ decisive.
The upper bounds in \cite[\S6]{WP} on $(1,8/7]$ and
$(8/7,5/4]$ sum separately to $0.229136824$ and
$0.316700072$. We obtain $0.221576$ and $0.302773$
on these two intervals. The first change comes mainly
from extending the two arithmetic estimates, the
second from the treatment of products with several
small prime factors.

The construction belongs to Harman's method \cite{Harman}.
Ford and Maynard \cite[\S3]{FM} study the role of
configurations left after applying Type~II. For moments
of truncated M\"obius sums see Granville, Koukoulopoulos
and Maynard \cite{GKM}.

A larger exponent $3/2$ is proposed in \cite{Carella}.
There is a problem with the use of Lemma~4.1 there.
With $b$ the positive root less than $p/2$, the fractional
part of $(X-b)/p$ exceeds $1/2$ when $b>X$.
For any fixed $0<\delta<1/2$, among primes $p\equiv1\bmod4$
in $(X^{1+\delta}/2,X^{1+\delta}]$, only $O(X)$ can have
$b\le X$. Each would divide some $m^2+1$ with $1\le m\le X$,
and each such integer has $O(1)$ prime factors in the range.
By the prime number theorem the sum with the minus sign
in that lemma, weighted by $\log p$, is therefore
$\gg X^{1+\delta}$. The proposed estimate for this sum
does not apply to the roots in the proof.

For $F(n)=n^2+h$ with $-h$ nonsquare, Everest and
Harman \cite[Conjecture~1.5]{EH} conjectured that $R_F(x)\sim x\log2$.
For $n^2+1$ see in particular Harman \cite{H} and the upper
bound $0.838$ of Runbo Li \cite[Theorem~1.9]{RL}.
Mine \cite[Theorem~1.4 and Corollary~1.5]{Mine} gives the
connection with smooth values and a lower bound of $0.543$
for $n^2+h$. We pass from the logarithmic count to an upper
bound for $R_F$ by weighting the same sieve estimates.

Grimmelt and Merikoski point out just after
\cite[Theorem~1.1]{GQ} that an exceptional zero would
help with an upper bound on the contribution of
small primes. For variable fields we shall also need
to estimate the products of large primes. We compare
the complete nonnegative weights with those for ordinary
integers, before expanding their signed parts.
This step lets us use only an upper estimate for
the primes that have a root. For Theorem~\ref{th:prim}
we need the reverse estimate as well.

\section{The logarithmic count}\label{sec:mass}

\subsect{Putting the progression in the polynomial}
It suffices to rule out sequences of counterexamples
with $T\to\infty$ and $\delta\to0$. Indeed, if no fixed
exponent works we can take $\delta=1/i$ and $T\ge i$
along a sequence. Use $0\le c<q$, put $X=T/q$ and
substitute $n=qj+c$. We use $F$ again for $F(qx+c)$.
Its height is $X^{o(1)}$, the field is unchanged and $j$
runs over an interval of length $X^{1-o(1)}$ in $[X,2X]$,
up to two endpoints. We will treat precisely this situation.

Write $U\prec V$ if $|U|\ll_\epsilon X^\epsilon V$
for every $\epsilon>0$, and $U\asw V$ if $U,V>0$
and both comparisons hold. Constants may depend on fixed
margins and orders of differentiation. A saving in the
exponent of $X$ always means a fixed positive saving.
For $X\le n\le2X$ in the new variables we have
$F(n)\asymp AX^2$, uniformly for large $X$.
Take $f=f_X\in C_c^\infty((1,2))$, nonnegative, of
integral one with $\norm{f^{(j)}}_\infty\prec1$ for each
fixed $j$. Put
\[
 t(u)=\frac{\log u}{\log X},\quad
 \rho(k)=\#\{n\bmod k:k\mid F(n)\},\quad
 \cA_k=\sum_{k\mid F(n)} f(n/X),\qquad \cB_k=X\frac{\rho(k)}k.
\]
We write $p$ for a prime. We call coefficients divisor
bounded if they are bounded in modulus by a constant
times a fixed power of the divisor function. Our estimates
also allow a factor $\prec1$ in this bound.

\subsect{Primes that have a root}
At primes outside $2A\Delta$, for $j\ge1$ we have
$\rho(p^j)=1+\chi(p)$, where $\chi$ is the primitive
quadratic character of the field. At the other primes
\begin{equation}\label{eq:bad}
  \rho(p^j)\le\min(p^j,4p^{v_p(2A\Delta)}).
\end{equation}
Use $(2An+B)^2\equiv\Delta\bmod p^j$. The square root
test has at most $4p^{v_p(\Delta)}$ solutions by removing
the valuation, and the linear map has fibres of size at
most $p^{v_p(2A)}$. By multiplicativity $\rho(k)\prec1$
on every polynomial range.

\begin{lem}\label{lem:primes}
For fixed $0<c_2<c_3$ and $X^{c_2}\le Y\le X^{c_3}$,
\begin{equation}\label{eq:real}
   \frac1Y\sum_p\rho(p)(\log p)\phi(p/Y)
                    \le \int_0^\infty\phi(u)\dd u+o(1)
\end{equation}
for each fixed nonnegative piecewise continuous test
with compact support in $(0,\infty)$. We have equality
up to $o(1)$ if the field is fixed or if assertion~1 of
Theorem~\ref{th:zero} holds.
\end{lem}

\begin{proof}
It suffices by positivity and smooth approximation to
use smooth tests. The contribution of $1$ in $1+\chi(p)$
is given by the prime number theorem. For $\chi$ the
conductor $d$ is $X^{o(1)}$. The smoothed explicit
formula gives, with Mellin transform $\widehat\phi$,
\begin{equation}\label{eq:zeros}
 \frac1Y\sum_p\chi(p)(\log p)\phi(p/Y)
      =-\sum_{\rho_*}Y^{\rho_*-1}\widehat\phi(\rho_*)+o(1)
\end{equation}
over the nontrivial zeros with multiplicity. Indeed
integrate $-L'/L$ against $Y^{s-1}\widehat\phi(s)$,
shifting from $2$ to $-1/2$. The trivial term at zero
is $O(1/Y)$, the integral is $O_\phi(Y^{-3/2}\log(2d))$
by the functional equation, and prime powers of exponent
at least two cost $O_\phi(Y^{-1/2}\log^2 Y)$. For the
standard contour shift, zero count and zero-free region
see \cite[Chapter~5]{IK}.

The real zeros contribute nonpositively. For the others
cut at height $H=(\log Y)^2$ by rapid decay and the bound
$O(\log(d(2+|t|)))$ for the number of zeros per unit
interval about $t$. Those with real part below $1/2$
contribute $o(1)$. Write $U=\log(d^2(H+2))=o(\log Y)$.
For the remaining nonreal zeros,
$1-\Re\rho_*\ge c_4/U$ for an absolute $c_4>0$.
The number with $1-\Re\rho_*\le u\le1/2$ is
$\ll\exp(3uU)$ by the log-free density estimate
\cite[Lemma~7.3]{KMT}. Partial summation bounds their
contribution in absolute value by a constant times
\[
       Y^{-1/2}e^{3U/2}
           +(\log Y)\int_{c_4/U}^{1/2}Y^{-u}e^{3uU}\dd u=o(1).
\]
Under either additional hypothesis real zeros satisfy
the same separation with a possibly smaller constant.
\end{proof}

Consequently, uniformly on compact ranges $0<c\le d$,
\begin{equation}\label{eq:primeharm}
   \sum_{X^c<p\le X^d}\rho(p)/p\le \log(d/c)+o(1).
\end{equation}
Sum \eqref{eq:real} on dyadic blocks and use partial
summation, with the same equality cases. Uniformity for
moving endpoints of a test follows by approximation from
a finite grid and positivity.

\subsect{The mass to be estimated}
Consider the positive measure
\begin{equation}\label{eq:measure}
     \nu_X=\frac1{X\log X}\sum_{p>X}\cA_p(\log p)\delta_{t(p)} .
\end{equation}
We will use
\begin{equation}\label{eq:total}
 \nu_X(\R)\ge1-o(1),\qquad
 \nu_X(\R)=1+o(1)\quad
     \text{in the equality cases of Lemma~\ref{lem:primes}}.
\end{equation}
Here is the argument, using two estimates proved below.
The logarithms of $F(n)$ have weighted sum
$(2+o(1))X\log X$ by summation of $f$. Higher prime powers
contribute $o(X\log X)$. For $p\le X^{1/6}$ count each
power $p^j\ll AX^2$ by
$\cA_{p^j}=\cB_{p^j}+O(\rho(p^j)(1+\norm{f'}_1))$.
The good primes contribute $O(X)$ to the main term
for $j\ge2$. At the bad primes \eqref{eq:bad} gives
\[
  \sum_{p\mid 2A\Delta}\sum_{j\ge1}
                 \frac{\rho(p^j)\log p}{p^j}
              \ll\log(2|A\Delta|)=o(\log X).
\]
The rounding cost is $\prec X^{1/6}$. For larger $p$
use the square estimate of Section~\ref{sec:transfer}.

For fixed small $\epsilon>0$ the same elementary count
for $p\le X^{1-\epsilon}$ costs $\prec X^{1-\epsilon}$
in rounding. Up to $X^\epsilon$ the main term is
at most $(2\epsilon+o(1))X\log X$. On the rest,
Lemma~\ref{lem:primes} gives an upper bound
$(1-2\epsilon+o(1))X\log X$ and, in the indicated cases,
the corresponding asymptotic. For $X^{1-\epsilon}<p\le X$
the uniform block bound of Section~\ref{sec:rosser}
gives $O(\epsilon X\log X)+o(X\log X)$ with an absolute
implied constant. Letting $\epsilon\downarrow0$ proves
\eqref{eq:total}.

Our aim is to bound the part of \eqref{eq:measure}
on $(1,1.36]$. For every bounded nonnegative piecewise
continuous $g$ with finitely many pieces we will prove
\begin{equation}\label{eq:domination}
  \limsup_{X\to\infty}\int_{(1,1.36]}g\,\dd\nu_X
        \le \int_1^{1.36}g(\alpha)G(\alpha)\dd\alpha
\end{equation}
with an explicit bounded $G$ satisfying
\begin{align}
  &\int_1^{5/4} G(\alpha)\dd\alpha<0.5244,\qquad
   G(\alpha)=\frac{2\alpha}{\alpha-3/4}
                   \quad (5/4<\alpha<1.36),       \label{eq:need1}\\
  &\int_1^{5/4}(1/\alpha-1/w_0)G(\alpha)\dd\alpha<0.06868,
                   \qquad w_0=1.35 .             \label{eq:need2}
\end{align}
Values of $G$ at isolated points are immaterial.

\subsect{A single block}
Fix $1<R<2$. Choose a smooth nonnegative function $\psi$
of compact support in $(1,2)$ with
$\sum_{j\in\Z}\psi(y/R^j)=1$ for $y>0$.
Divide a bump, positive on an interval of ratio exceeding
$R$, by the sum of its translates. Then
\[
           \int_0^\infty\psi(y)\frac{\dd y}y=\log R .
\]
Use the blocks $K=R^j$, $\alpha=t(K)$ and set
\[
        h_K(k)=\psi(k/K)\log k,\qquad
        E_k=\cA_k-\cB_k .
\]
For $k$ on the support, $\alpha<t(k)<\alpha_+=\alpha+\log_X2$.
The normalization of a block in \eqref{eq:measure}
is $X\log R$, followed by summation with mesh
$\log R/\log X$ in $\alpha$.
We shall bound
\begin{equation}\label{eq:block}
          \frac1{X\log R}\sum_p h_K(p)\cA_p
\end{equation}
on compact subintervals between the finitely many changes
of formula. A bounded estimate on all blocks, including
the ones meeting the endpoints, follows from the upper
sieve in Section~\ref{sec:rosser}.

\subsect{Two arithmetic estimates}
Write $m\sm M$ for $M<m\le2M$. For $a_0=\alpha-1>0$
put
\begin{equation}\label{eq:extended}
 D_0^*=\max\{1/2,4(1-2a_0)/7\},\qquad
 b^*=\max\{(1-a_0)/3,2/5-2a_0\}.
\end{equation}

\begin{prop}\label{prop:input}
For sufficiently small fixed $\eta>0$ there is $c>0$
with the following properties.
\begin{enumerate}
\item For $X^{19/20}/2\le K\le 2X^{1.36}$ and fixed $h\ge0$,
\begin{equation}\label{eq:I}
 \sum_{d\le X^{1/2-\eta}}\tau(d)^h
           \abs{\sum_{d\mid k}h_K(k)E_k}\ll X^{1-c}.
\end{equation}
\item For $MN\asymp K$, divisor bounded $u_m,v_l$ and
$X^{1+\eta}\le K\le 2X^{1.36}$,
\begin{equation}\label{eq:II}
       \sum_{m\sm M,\ l\sm N}u_m v_l h_K(ml) E_{ml}
                     \ll X^{1-c}
\end{equation}
whenever $X^{a_0+\eta}\le N\le X^{(1-a_0)/3-\eta}$.
\item On compact subintervals of $0<a_0<1/16$
one can replace $1/2$ in \eqref{eq:I} by $D_0^*$.
On compact subintervals of $0<a_0<1/25$ one can
replace $(1-a_0)/3$ in \eqref{eq:II} by $b^*$.
Here $c$ may also depend on the compact subinterval.
\end{enumerate}
\end{prop}

The first two ranges come from the estimates of
Grimmelt and Merikoski \cite[Corollaries~7.1 and~7.2]{GQ}
for their family and from \cite[Theorems~2.1 and~19.1]{Sectors}
for fixed quadratics. Appendices~\ref{sec:bases}--\ref{sec:variance}
give a proof in the present uniformity from the kernel
estimate \cite[Theorem~1.1]{GK}. We will also use
\eqref{eq:var}, the interval form of Type~II there,
on a different product after the divisor switch.
Appendices~\ref{sec:farey} and~\ref{sec:orders}
prove the last part.

\section{Starting the sieve at a divisor}\label{sec:transfer}

The only factors on which we can apply \eqref{eq:II}
have exponents in a short interval. We first use this
interval to impose roughness, then to discard many of
the remaining composite numbers.
Work on compact subintervals of $1<\alpha<5/4$,
excluding the breakpoints of \eqref{eq:extended}.
We keep the margins in the parameters
\begin{equation}\label{eq:pars}
 \begin{split}
 D_0&=D_0^*-3\eta,\qquad
 a=a_0+4\eta,\qquad b=b^*-4\eta,\\
 C&=D_0-a,\qquad r=\min(a,b-a).
 \end{split}
\end{equation}
This convention leaves room for dyadic subdivisions.
The two-group argument below extends
\cite[Lemmas~4.1 and~4.2]{WP} and
\cite[Section~3]{Triangle} to the levels in \eqref{eq:extended}.
Take $\eta$ sufficiently small for $0<a<b<C$ and
$K\ge X^{1+\eta}$. We always have $r>0$.
In stating limiting densities we shall set $\eta=0$.

Let $\cS$ be the set of squarefree $k$ on the block such that
\begin{equation}\label{eq:gap}
 \begin{split}
     &t(p)\ge r\quad\text{for all }p\mid k,\\
     &t(d)\notin[a,b]\quad\text{for all }d\mid k .
 \end{split}
\end{equation}
All the primes on the block belong to $\cS$.
We say a weight $H$ transfers if
\begin{equation}\label{eq:trans}
          \sum_k h_K(k)H(k)E_k\ll X^{1-c'}
\end{equation}
for some fixed $c'>0$. The exponent may depend on all
the fixed margins. We require uniformity on the compact
subinterval, with those margins held fixed.

\subsect{Comparisons}
Inside \eqref{eq:II} we can impose any fixed number of
comparisons between real functions of the two variables,
one function on each side per comparison. The same holds
for lists of factorizations on each side provided the
multiplicities are divisor bounded. For a single comparison
rank both lists of values together, breaking ties according
to the chosen strict or weak inequality. If there are $L$
entries in all, the test on the rank difference is an
interval on the cyclic group of order $2L+1$. The sum of
the absolute Fourier coefficients is $O(\log(2L))$ by the
geometric progression formula. The phases separate and
can be inserted before collecting factorizations. Here
$L$ is at most polynomial in $X$. A product of a bounded
number of these tests thus costs a power of $\log X$.
In particular one can compare arbitrary subproducts of
the primes in the two lists, by taking quotients on
either side. We use dyadic ranges for the two variables.
The margins in \eqref{eq:pars} allow for the endpoints of
these ranges.

\subsect{Squares}
With a fixed positive lower bound for $r$, terms divisible
by $p^2$ for some $p\ge X^r$ can be omitted from either
sequence at a power saving, even with divisor bounded weights.
This follows for $\cB$ by summing $1/p^2$. For $\cA$
we can count all pairs $n,d$ with $X<n<2X$, $d\ge X^r$
and $d^2\mid F(n)$. Up to $d=X^{2/3}$ the count is
\[
           \ll X^{o(1)}(X^{1-r}+X^{2/3})
\]
by counting roots. For larger $d$ fix $u=F(n)/d^2\prec X^{2/3}$.
The equation
\[
                  (2An+B)^2-4Au d^2=\Delta
\]
has $\prec1$ solutions in this range. If $4Au$ is a
square use the factorization of the left side. Otherwise
$2An+B+d\sqrt{4Au}$ generates an integral ideal of norm
$|\Delta|$ in a quadratic field. There are at most
$\tau(|\Delta|)$ such ideals, by prime ideal factorization.
For a given ideal both real absolute values of its possible
generators lie between $X^{-2}$ and $X^2$ for large $X$,
using their nonzero integral norm and the height bound. Ratios are units and the positive logarithms
of absolute values of real quadratic units have spacing at
least $\log((1+\sqrt5)/2)$, from the integral trace and
norm. This proves the claimed uniform bound. All additional
divisor weights and the multiplicity of $k\mid F(n)$ are
$X^{o(1)}$.

\begin{lem}[Two groups of marked primes]\label{lem:mark}
For $k\in\cS$ sum a weight over a fixed number of distinct
marked prime factors of $k$, split into two disjoint groups
of products $u$ and $v$, possibly empty, with
\[
                 t(u)<a,\qquad t(v)\le C .
\]
Use any fixed comparisons of subproducts with each other
or with thresholds, and bounded weights on individual
primes. Extend the sum by zero outside $\cS$.
It transfers.
\end{lem}

\begin{proof}
Impose first just $t(p)\ge r$ on the marked primes. Fix
a marking and write $k=uvl$. To impose roughness on $l$
let $P^-(d)$ and $P^+(d)$ denote the least and greatest
prime factors of $d$, with $P^-(1)=\infty$ and $P^+(1)=1$.
Use
\begin{align}
 \ind_{P^-(l)\ge X^r}
   &=\sum_{\substack{d\mid l,\ P^+(d)<X^r\\ ud<X^a}}\mu(d)
    +\sum_{\substack{d\mid l,\ P^+(d)<X^r\\
                      ud/P^-(d)<X^a\le ud}}
       \mu(d)\ind_{P^-(l/d)\ge P^-(d)} .               \label{eq:stop}
\end{align}
In the full inclusion--exclusion, take the primes of each
squarefree divisor in decreasing order. If $u$ times their
product reaches $X^a$, retain the shortest initial segment
$d$ for which this happens. Summing over the unused smaller
primes gives precisely the last indicator. This argument
allows repetitions among the prime factors of $l$.

In the first sum collect by $uvd\le X^{D_0}$ and apply
\eqref{eq:I}. The residual multiple is free. In the second,
$ud$ is squarefree on the support of $\mu(d)$ and
\[
               a\le t(ud)< a+r\le b .
\]
Use $ud$ as the short variable in \eqref{eq:II} and
$v(l/d)$ as the other one. The final test in \eqref{eq:stop}
and all cross conditions are comparisons as above.
The number of ways of assigning primes to the marked
positions and the parts $d$ and $l/d$ is divisor bounded
on each side. This proves transfer with just the roughness
condition. We may now omit the repeated primes by the
square estimate.

It remains to subtract the squarefree rough integers
having a divisor in the band $[a,b]$ of exponents.
List all prime factors in increasing order. Their number
is at most $\alpha_+/r$, bounded independently of $X$.
For each length fix an order on the subsets of positions
and specify the first subset whose product has exponent
in the band. Its product is the short variable of
\eqref{eq:II}. The ordering, the original marks and the
failure of all earlier subsets are a bounded combination
of the permitted tests. In particular strict ordering
across the two lists already enforces disjointness.
Applying \eqref{eq:II} and summing proves \eqref{eq:trans}.
\end{proof}

For example, one can mark two intersecting squarefree
divisors by putting the first in $u$, recording the
intersection within that group, and putting the new
primes of the second in $v$. The lemma charges each
prime in the intersection just once.

\section{Comparison with ordinary integers}\label{sec:reference}

Suppose that a weight $W(k)$ supported on squarefree
integers with $P^-(k)\ge X^s$, for $s>0$ fixed,
transfers and majorizes the prime indicator.
The block \eqref{eq:block} is then at most
\[
          \frac1{\log R}\sum_{k}\frac{\rho(k)}k h_K(k)W(k)+o(1).
\]
We give an upper estimate for the sum on the right,
also valid for any bounded nonnegative weight with the
same support and the regularity stated below.
In Section~\ref{sec:linear} we will reach such a sum
by first removing the small primes in the reference
sequence.

\subsect{Products of primes}
With a bounded number of distinct prime factors of exponents
$t_i$ bounded away from zero, use the product measure
$\prod_i\dd t_i/t_i$. Take its density in the sum of
the exponents, evaluated at $\alpha$, and multiply by
$\alpha$. Thus with $j$ ordered positions and a weight
$H$, the rule is
\begin{equation}\label{eq:measuremodel}
 \alpha\int H(t_1,\ldots,t_j)
             \frac{1}{t_j}\prod_{i<j}\frac{\dd t_i}{t_i},
                \qquad t_j=\alpha-\sum_{i<j}t_i .
\end{equation}
For unordered factors use $1/j!$ with a symmetric weight,
or integrate on one ordered region. A choice of disjoint
marked subproducts accordingly gives independent groups
in the integral, with a factorial for each unordered group.
This is the multinomial identity for assigning the positions.
Independence here refers to the product measure before
the total exponent is fixed.

To verify the rule, first sum the last prime. Fixing the
others, one needs, for $Y$ a fixed positive power of $X$
or larger on a polynomial range,
\[
      \sum_p\frac{\rho(p)}{p}\psi(p/Y)
        \le \frac{\log R+o(1)}{\log Y}.
\]
This is Lemma~\ref{lem:primes},
also with a restriction to a subinterval, replacing $\log R$
by the corresponding integral. Here $Y=K/\prod_{i<j}p_i$.
Multiply by $\log k=\alpha\log X+O(1)$ and use
$\sum_{X^c<p\le X^d}\rho(p)/p\le\log(d/c)+o(1)$ for
the other variables, for $0<c\le d$ in a fixed compact
subset of $(0,\infty)$. Coincidences can be dropped by
the square estimate or by summing $1/p^2$.
The prime alone costs at most one. For the ordinary
integers, meaning the same sum with $\rho(k)$ replaced
by $1$, the rule is an equality in the limit. In
particular, when subtracting a cost we will do so
\emph{after} passing to ordinary integers. This requires
nonnegativity of the complete weight. Applying the upper
bound to each term of an alternating sum would be invalid.

For fixed $s$ the weights used here are uniformly bounded,
piecewise smooth functions on
regions cut out by linear inequalities in the exponents,
with bounded first derivatives on each piece for parameters
in the indicated compact subintervals.
After the substitution for $t_j$ the boundary hyperplanes
of proper nonempty subproducts have measure zero, with
neighbourhoods of width $\xi$ costing $O(\xi)$ for fixed
lower bound on the exponents and fixed $j$. Restrictions
on the entire product are settled by the block itself.
Thus one can first approximate on fixed small boxes,
omitting boundary boxes at this cost, and then let
the mesh decrease. On boxes where the weight is continuous we apply
the prime upper bound to its supremum on the box,
which is nonnegative. This also proves uniformity as the
thresholds vary on the compact subintervals used here.
At fixed margins apply the rule with \eqref{eq:pars} and
replace $\alpha_+$ by $\alpha$ in the limit. On each
compact subinterval $r$ remains bounded below as
$\eta\downarrow0$. The same argument gives the limiting
integrals on setting $\eta=0$.

\subsect{Groups without small primes}
For a group of exponent $T>0$ with all its prime exponents
at least $s>0$, the density before multiplication by
$\alpha$ is
\[
             \frac1s\omega(T/s),
\]
where $\omega$ is Buchstab's function. An optional empty
group also has a unit atom at zero. To see the formula
scale by $s$. In the density at $u$ multiply by
$u=\sum t_i$ in the new units and distinguish the
corresponding factor. Its measure becomes Lebesgue measure
on $[1,\infty)$. The factorial drops from $j!$ to $(j-1)!$.
Thus the density vanishes below one and satisfies
\[
            u\omega(u)=1+\int_0^{u-1}\omega(v)\dd v
                       \quad (u\ge1).
\]
For $1\le u\le2$ this gives
$\omega(u)=1/u$, and on $[2,3]$ it gives
$\omega(u)=(1+\log(u-1))/u$. We use
\begin{equation}\label{eq:omega}
 \begin{split}
   1/2\le\omega(u)\le1 &\quad(u\ge1),\\
   \omega(u)\le B_*=0.56722 &\quad(u\ge2),\\
   \omega(u)\ge L_*=0.5607 &\quad(u\ge2.47),\\
   L_4=0.56138\le\omega(u)\le0.5616 &\quad(u\ge4).
 \end{split}
\end{equation}
See \cite[Lemma~4.3]{WP}, \cite[(2.5)]{M} and \cite{W}
for bounds of this kind. Section~\ref{sec:certificate}
verifies all the inequalities we use.

\subsect{A group with forbidden primes}
Consider a group of exponent $T>0$, rough at $z$ in
logarithmic units. Suppose it contains no prime from
a union $\mathcal B$ of intervals above $z$ with
$\int_{\mathcal B}\dd u/u=L$. Suppose also that
$T\ge2z$ and $T-u-v>0$ throughout
$\mathcal B\times\mathcal B$. If
\[
 \omega((T-u)/z)\ge l,\qquad \omega((T-u-v)/z)\le h
\]
there, with $l,h>0$, its density is at most
\begin{equation}\label{eq:res}
   \frac{\mathcal C(L,l,h)}{z},\qquad
   \mathcal C(L,l,h)=B_*-lm+hm^2/2,\quad m=\min(L,l/h).
\end{equation}
Indeed, use a subset of harmonic measure $m$ and stop
inclusion--exclusion after pairs. The strict condition
on $T-u-v$ rules out atoms in both correction terms.
The bound decreases with $L,l$ and increases with $h$,
as one sees by minimizing over $0\le m\le L$.

\section{Marking the large primes}\label{sec:weight}

Let $k\in\cS$. The primes of exponent below $a$ are
called small. The others have exponent above $b$.
For any number $V$ of the form
\[
 V=\sum_{\substack{d\mid k\\ t(d)<a}}\mu(d)c(d),\qquad
 c(d)\in\{0,1\},\quad c(1)=1,
\]
with a divisor test depending only on $d$, put
\[
       U=\sum_{\substack{p\mid k\\ b<t(p)\le C}}w(t(p)),\qquad
       W=\frac{V(V+1)}2-VU,\quad 0\le w\le1.
\]
Extend $W$ by zero outside $\cS$.
If $U\le1$ whenever $V>0$, then $W$ majorizes the
prime indicator, since $U=0,V=1$ on primes and $V$ is
integral. It transfers by Lemma~\ref{lem:mark} applied
to the expansion of the square and to the cross term.
Here $c(d)$ must be a permitted test of the marked
factors, as in that lemma. The choice $c(d)=1$ in
\cite{Triangle} permits a treatment by pairs of divisors.
We use just $1$ and the primes for $d$, giving
\begin{equation}\label{eq:basic}
       V=1-k_s,\qquad
       W=1-k_s+\binom{k_s}2-(1-k_s)U ,
\end{equation}
where $k_s$ counts the small prime factors. We will
modify the first three terms when $k_s$ can be large.

\subsect{No small prime}
For $0<a_0<1/7$ away from the endpoints and junctions,
$r=a$ and $k_s=0$. In the limiting parameters
\begin{equation}\label{eq:earlypars}
   a=a_0,\quad b=b^*,\quad C=D_0^*-a,\quad
   \alpha=1+a,\quad h=\alpha-3b
\end{equation}
there are at most three primes since $4b>\alpha$.
The weights are those of \cite[\S5.1]{WP}, with
a change of levels. We explain the use of margins.
The actual tests always use \eqref{eq:pars} before
letting $\eta$ decrease to zero. A ramp with positive
slope whose denominator is $h>0$ uses $\alpha_+-3b$
in that denominator. For the decreasing ramps use
$\alpha-3b$. We thus enforce the inequalities on the
whole block.

When $0<a<1/37$ we have $3b>\alpha$ and $C>\alpha/2$.
Mark every prime with exponent in $(b,\alpha/2]$
with weight one. Two such primes cannot be present,
since $k>X^\alpha$. In the reference integral every
semiprime has its smaller prime marked. Hence we can take
\begin{equation}\label{eq:exact}
                    G(\alpha)=1\qquad(0<a<1/37).
\end{equation}
For a fixed field equality holds in the limiting
block estimate. Indeed, marking up to $\alpha_+/2$
instead gives a minorant, since every semiprime is
then marked at least once. The two limits agree.
This recovers the first range of \cite[Theorem~1.3]{Arcs}
for the present smooth blocks.

For $1/37<a<1/16$, $2C<\alpha$. When $a<1/35$
we still have $3b>\alpha$. Put $w=1$ on $(b,C]$.
For $a>1/35$ we have $h>0$ and $b+h\le C$. Put
$w(t)=\min(1,(t-b)/h)$. A semiprime has at most one
mark. In a triple all three exponents are at most
$b+h$ and their three excesses over $b$ sum to $h$.
Thus the total mark is at most one and is exactly
one on triples in the limiting integral. The density
of semiprimes in the smaller exponent $t$ is
$1/t+1/(\alpha-t)$ by \eqref{eq:measuremodel}.
Integrating above $C$ and adding the unsuppressed
fraction near $b$, as in \cite[(7)]{WP}, gives
\begin{equation}\label{eq:semiprimes}
 G(\alpha)=1+\log\frac{\alpha-C}{C}
   +h_+\int_0^1(1-s)
        \left(\frac1{b+h_+s}+\frac1{\alpha-b-h_+s}\right)\dd s ,
        \qquad h_+=\max(0,h).
\end{equation}

\subsect{A shorter interval of marks}
For $1/16<a<1/7$ use $s=(t-b)/h$, $h=2a$.
Define $[x]_0^{1/2}=\max(0,\min(x,1/2))$ and
$w_m(t)=[1/3+m(s-1/3)]_0^{1/2}$. The following
table specifies $w$ on $(b,C]$. Each entry is used
from the stated left endpoint to the next one.
\begin{equation}\label{eq:wtable}
\begin{array}{c|cccccccc}
 a&1/16&0.080&0.090&0.106&0.114&0.120&0.123&1/8\\
 \hline
 w&s&w_{-1/2}&w_{-1}&w_{-2}&w_{-4}&w_{-8}&w_{-16}&1/2
\end{array}
\end{equation}
The first mark is at most one since $C\le b+h$.
On a triple the three values of $s$ sum to one
in the limit. The increasing ramp therefore works
on every subset. For $m<0$, if three marks are
positive their sum before clipping above is at most
one, by the choice of denominator. Two clipped marks
always suffice for the same inequality. For $a>1/8$
we have $3C<\alpha$, so three marks cannot occur.
Restrictions at a junction will be removed at the
end. The choice of slopes fixes a piecewise weight
and needs no optimality assertion.

In this range take, as in \cite[(8)]{WP},
\begin{equation}\label{eq:large}
 G(\alpha)=\frac{\alpha}{b}\left(
   \omega(\alpha/b)-
      \int_b^C w(t)\omega((\alpha-t)/b)\frac{\dd t}{t}\right).
\end{equation}
This applies the density of Section~\ref{sec:reference}
first to the whole group and then with a single
distinguished prime. There is no atom at zero in the
second term, since $C<\alpha$.

\section{How far to continue inclusion--exclusion}\label{sec:pairs}

Use $1/7<a_0<5/21$. We describe first the exact
majorant, including the margins. The small primes
have exponents in $[r,a)$ with $r=b-a$.
For prime factors chosen in decreasing order, write
$t_1>\cdots>t_j$ for their exponents.

\subsect{A test with a repeated entry}
At each odd length $j=1,3,5$, ask whether the list
\begin{equation}\label{eq:pack}
                  t_1,\ldots,t_j,t_j
\end{equation}
can be split into two groups of sums $<a$ and $\le C$
respectively. Expand inclusion--exclusion over the small
primes, stopping \emph{before} a negative term if the
answer is no. Stop before every seventh term.
Write $H$ for the resulting sum including the unit.
Every single prime passes, so the first three degrees
give exactly the first three terms of \eqref{eq:basic}.
For instance, take $a=0.20$, $C=0.30$ in the limit.
The list $0.151,0.146,0.136,0.136$ fails, already by
its total. The list $0.100,0.096,0.094,0.094$ passes,
since the first two fit in the first group and the
last two in the second. In the actual expansion an
entry equal to the last is only used for the test.

An accepted odd term and every immediate continuation
transfer. For a continuation replace the extra copy of
$t_j$ by the new, smaller exponent. When several
assignments work we take the first in a fixed order.
The test only requires comparisons of subproducts,
possibly using a square, so Lemma~\ref{lem:mark}
applies.

The contribution of a first refusal together with all
its descendants in the full inclusion--exclusion is
$-1$ if there is no smaller small prime in the cofactor,
and zero otherwise. This follows by summing first over
the unused smaller primes. Thus
\begin{equation}\label{eq:excess}
 H-\ind_{k_s=0}=
   \#\{\text{first refusals ending at the least small prime of }k\}.
\end{equation}
This includes the compulsory refusal at length seven.
Our rule is based on \cite[(10)--(11)]{WP}, where the
test is on a subset of the first three positions and
the expansion always stops before the fifth.

\subsect{The mark and its cost on pairs}
On $\cS$ use
\begin{equation}\label{eq:gapweight}
                   H-(1-k_s)U .
\end{equation}
Extend by zero elsewhere. The subtracted terms transfer
by Lemma~\ref{lem:mark}. When $k_s\ge1$ the weight is
nonnegative by \eqref{eq:excess}. When $k_s=0$ we need
$U\le1$. For $a_0<0.21$ use one of the following marks
on $(b,C]$, or zero, as in \cite[(9)]{WP},
\begin{equation}\label{eq:marks}
    \min\left(\frac12,\frac{t-b}{\alpha_+-4b}\right),
     \qquad \frac14,\qquad
                   \frac13\ind_{t<\alpha/4}.
\end{equation}
These integers have at most four factors. In a product
of four, the excesses over $b$ sum to at most
$\alpha_+-4b$ and at most three exponents are below
$\alpha/4$. In a triple, $3C<\alpha$ permits at most
two marks. This proves the assertion. For $a_0\ge0.21$
use zero. Primes have weight one throughout.

We now take the limiting parameters
\begin{equation}\label{eq:midpars}
   a=a_0,\qquad b=(1-a)/3,\qquad r=b-a,\qquad
                   C=1/2-a=a+3r/2 .
\end{equation}
With $w$ any limiting mark put $L_w=\int_b^C w(t)\dd t/t$.
The cost at $k_s=0$ is given by the right side of
\eqref{eq:large}, since only factors above $b$ occur.
Here $\alpha/b\ge4$ and $(\alpha-C)/b\ge 11/4$.
Hence it is at most
$\alpha(0.5616-L_*L_w)/b$.

For $k_s\ge2$ count $k_s-1$ by pairing the least small
prime of exponent $z$ with any one other small prime
of exponent $q$. We only need $q+z\notin[a,b]$.
In addition to the pair, distinguish the marked prime.
The remaining group is rough at $z$ and has exponent
$T>\alpha-2a-C=1/2$. It has no prime of exponent in
$[a,1/4]\subset[a,b]$. After removing one exponent
from this interval more than $1/4>z$ remains, and after
two the remainder is still positive. By \eqref{eq:res}
the cost of this group is at most $c(a)/z$, with
\begin{equation}\label{eq:c}
 c(a)=\mathcal C(\log(1/(4a)),1/2,1)\le0.545 .
\end{equation}
For the inequality use $a\le5/21$ and
$\log(21/20)>1/21$. The cost of the term $(k_s-1)U$
is thus at most $\alpha c(a)L_w J$, where
\begin{equation}\label{eq:J}
 J=\int_r^a
  \left(\Lp\frac{a-z}{z}+\log\frac{a}{\max(z,b-z)}\right)
                                      \frac{\dd z}{z^2}.
\end{equation}
Here $\Lp x=\log\max(1,x)$. Put $d=r/a$ and set
$e(y)=y\log y-y+1$ for $y>1$ and zero otherwise. Then
\begin{equation}\label{eq:Jvalue}
    aJ=1+\frac{\log(1/d)-2}{1+d}+e(1/d-1).
\end{equation}
In the first term of \eqref{eq:J} substitute $y=a/z-1$.
Split the second at $b/2$ and integrate by parts.
The product $aJ$ increases with $a$ by inclusion of
the normalized pair domains as $d$ decreases.

Together these terms cost at most
\begin{equation}\label{eq:paircost}
    G_2(\alpha)=\alpha\left(\frac{0.5616}b
       -\left(\frac{L_*}b-c(a)J\right)_+\max_w L_w\right),
\end{equation}
where $x_+=\max(0,x)$. Use the most profitable mark or
zero as indicated. We still have to count the excess
\eqref{eq:excess}.

\subsect{Two regions for the first refusal}
Write $p>q>z$ locally for three exponents in $(r,a)$.
Boundary equalities in this calculation are immaterial.
All subset sums must avoid $[a,b]$. Under this condition
the test at three fails exactly in one of the regions
\begin{align}
  {\rm A}\quad &q+z>b ,\notag\\
  {\rm B}\quad &q+z<a,\qquad q+2z>C,\qquad p+z>C . \label{eq:AB}
\end{align}
In A no two of $p,q,z$ fit in the first group, and
$q+2z>b+r>C$. To put both copies of $z$ there would
require $2z\le a$ and $p+q\le C$, whereas
$p+q>2b-2z\ge2b-a>C$. If $q+z<a$ we can take $p$
alone in the first group when $q+2z\le C$ and take
$q,z$ there when $p+z\le C$. When both inequalities
fail, $p$ must be alone and the remaining group exceeds
$C$. This proves the test. Conversely, in the indicated
regions all subset sums of the three original entries
automatically avoid $[a,b]$, since $C>b$.
For fixed $z$ the two masses in $\dd p\,\dd q/(pq)$ are
\begin{equation}\label{eq:areas}
 A_z=\frac12\log^2\frac{a}{\max(z,b-z)},\qquad
 B_z=\Lp\frac{a}{C-z}\ \Lp\frac{a-z}{\max(z,C-2z)} .
\end{equation}
In B the ordering is automatic since $p>C-z>a-z>q$.

The group left has exponent $T=\alpha-p-q-z$, is rough
at $z$ and has no exponent in
\[
  [a,b]\ \cup\ [\max(z,a-z),b-z],
\]
where a reversed interval is empty. The two intervals
have disjoint interiors since $z\ge b-a$. Their harmonic
measure is
\[
   L_A=\log(b/a)+\Lp\frac{b-z}{\max(z,a-z)} .
\]
In B we can also exclude
$[a-q,\min(b-q,a-z)]$ using $q+z<a$. This interval is
above $z$ and meets the preceding intervals at most at
an endpoint. Its harmonic measure is increasing in $q$.
With $q_0=\max(z,C-2z)$ we may therefore use
\begin{equation}\label{eq:LB}
   L_B=L_A+\Lp\frac{\min(b-q_0,a-z)}{a-q_0}
                  \qquad (B_z>0).
\end{equation}

In A we have $T>3b-z>2b$. Thus in \eqref{eq:res}
we can use $l_A=1/2$ and $h_A=1$, increasing $l_A$
to $L_*$ if $2b\ge3.47z$ and lowering $h_A$ to $B_*$
if $b\ge3z$. Indeed $T-b>2b-z$ and $T-2b>b-z$.
In B, $T>3b$ and $z<a/2$, so $T-b>4z$ and
$T-2b>2z$. This gives the upper bound
\begin{equation}\label{eq:triplecost}
  G_3(\alpha)=
   \alpha\int_r^a
    \big(A_z\mathcal C(L_A,l_A,h_A)+
        B_z\mathcal C(L_B,L_4,B_*)\big)\frac{\dd z}{z^2},
\end{equation}
with the last term omitted when $B_z=0$.

\section{Integrating the two longer lists}\label{sec:long}

Let $j=5$ or $7$. In a first refusal, the preceding
odd test has passed. Replacing the duplicate by the
following prime gives
$\sum_{i<j}t_i\le1/2$. Thus the remaining exponent
after all $j$ primes have been selected is greater than
$1/2$, and the least prime test in \eqref{eq:excess}
makes the rest rough at $t_j$. As in \eqref{eq:c}
its density is at most $0.545/t_j$.
For fixed $a$ let $\mathcal T_j(a)$ be the set
\[
  a>t_1>\cdots>t_j>r
\]
with no subset sum in $[a,b]$, passing all preceding
odd tests and, when $j=5$, failing the current one.
The bound used for $1/7<a<5/21$ is
\begin{align}
 G(\alpha)&=G_2(\alpha)+G_3(\alpha)+G_5(\alpha)+G_7(\alpha),
                                               \label{eq:Gmid}\\
 G_j(\alpha)&=0.545\,\alpha\int_{\mathcal T_j(a)}
                 \frac1{t_j}\prod_{i=1}^j\frac{\dd t_i}{t_i}
                  \qquad (j=5,7).             \label{eq:Glong}
\end{align}
Each tuple contributes with its own multiplicity. For
example, two different refusals ending at the same least
prime both occur in \eqref{eq:excess}.

\subsect{One interval in the scale}
In the integral of $G_j$ over $\alpha$ set
\begin{equation}\label{eq:normal}
 x_i=t_i/a,\qquad d=r/a,\qquad
 a=\frac1{4+3d},\quad
 \frac{1+a}{a}\abs{\frac{\dd a}{\dd d}}
                  =\frac{3(5+3d)}{(4+3d)^2}\le\frac{130}{147}.
\end{equation}
Here $1/15<d<1$ and the function on the left decreases.
Fix the ordered $x_i$ between $1/15$ and one.
The allowed $d$ form an interval, possibly empty.
First, $d<x_j$. Each subset sum $S$ of the $x_i$
which is at least one requires $d<S-1$.
For each odd prefix let $V_*$ be the least sum left
after removing a sublist of sum at most one from that
prefix with its last entry duplicated. We ignore boundaries,
so the test passes precisely when
\begin{equation}\label{eq:lower}
                  d\ge 2(V_*-1)/3 .
\end{equation}
This follows from $C/a=1+3d/2$. Apply the lower bounds
for all preceding odd lengths, and the opposite upper
bound at five if $j=5$.

On a product of cells the interval can be enlarged
as follows. Bound $x_j$ above. If a subset sum of the
lower endpoints is at least one, use the corresponding
sum of upper endpoints for $S$ in the upper bound.
Compute $V_*$ at lower endpoints for each required
success, and at upper endpoints for a required failure.
In fact $V_*$ is nondecreasing in every entry. Increasing
an entry can only restrict the set of removable sublists,
and for each one retained the remaining sum cannot
decrease.

Let $l$ be the resulting upper bound for interval length,
and let $u$ be the lower endpoint for $x_j$. A cell
$I$ occurring $m_I$ times contributes the factor
$(\int_I\dd x/x)^{m_I}/m_I!$ by ordering. Consequently
a box contributes at most
\begin{equation}\label{eq:box}
       0.545\frac{130}{147}\frac lu
         \prod_{I:m_I>0}\frac{1}{m_I!}
                          \left(\int_I\frac{\dd x}{x}\right)^{m_I}.
\end{equation}
This only requires one enumeration in each of the two
dimensions $5,7$. There is no outer mesh in $a$.

\section{Removing very small primes}\label{sec:linear}

The last two ranges use upper sieves. Their coefficients
are signed, and they may involve primes much smaller
than any fixed power of $X$. To use the comparison
of Section~\ref{sec:reference} we first replace a short
part of the sieve by an exact roughness condition.
We do this in the reference sequence, where the
support restriction on a short divisor is no longer
needed. The approximation below also avoids a uniform
asymptotic for the Mertens product of a varying field.

\subsect{Local densities}
Write
\[
  \cD(s)=\sum_{k\ge1}\rho(k)k^{-s}
       =\frac{\zeta(s)L(s,\chi)}{\zeta(2s)} H_F(s)
            \qquad(\Re s>1).
\]
Outside $2A\Delta$, the factors are $1$ or
$(1+p^{-s})/(1-p^{-s})$ according to $\chi(p)$.
Write $\cD_p(s)$ for the local series, put
$c_F=\operatorname{Res}_{s=1}\cD(s)>0$ and set
\begin{equation}\label{eq:g}
 g(p)=1-1/\cD_p(1),\qquad g(d)=\prod_{p\mid d}g(p)
          \quad (d\text{ squarefree}),\qquad
 \cV(y)=\prod_{p<y}(1-g(p)).
\end{equation}
We have $0\le g(p)<1$, with $g(p)=0$ or $2/(p+1)$
at good primes.

For squarefree $d$ and $1\le L\le X^{O(1)}$, if $H$
is smooth on a fixed compact subinterval of $(0,\infty)$,
extended by zero, with derivatives $\prec1$, then
\begin{equation}\label{eq:local}
 \sum_{j\ge1}\frac{\rho(dj)}j H(j/L)
 =c_F d g(d)\int_0^\infty H(u)\frac{\dd u}u
                  +O(X^{o(1)}L^{-1/2})
\end{equation}
for $d$ of polynomial size in $X$. In fact the Dirichlet
series of $\rho(dj)$ is $d^s\sum_{d\mid k}\rho(k)k^{-s}$.
At good $p\mid d$ the original Euler factor is multiplied
by zero or $2p^{-s}/(1+p^{-s})$ before multiplication
by $d^s$. At bad primes replace the local factor
directly by $\cD_p(s)$ or $\cD_p(s)-1$ as required,
dividing only by the local factor of
$\zeta(s)L(s,\chi)/\zeta(2s)$. By \eqref{eq:bad} the
combined correction at bad primes, including their
part of $d^s$, is $\prec1$ for
$1/2+\epsilon\le\Re s\le2$. Shifting the Mellin integral
to $\Re s=1/2+\epsilon$ in this series proves
\eqref{eq:local}, since $L(s,\chi)$ has polynomial
growth in the conductor and height, and $\epsilon$
can be arbitrarily small. For a test with support
endpoints varying by $X^{o(1)}$ factors, subdivision
and rescaling with the same derivative bounds gives
the same estimate.

On multiples of $d$ the sum of $h_K(k)\cB_k$ therefore
equals
\begin{equation}\label{eq:expect}
     g(d)Xc_F\int_0^\infty\psi(y)\log(Ky)\frac{\dd y}y
             +O(X^{1+o(1)}(Kd)^{-1/2}).
\end{equation}
Consequently for divisor sums supported on squarefree
$d\le KX^{-\epsilon}$ with coefficients $\prec1$, we
can evaluate the main term by expectation in the
independent model where $p$ occurs with probability
$g(p)$. The total error saves a power of $X$.
We shall also use, for fixed $\kappa>0$,
\begin{equation}\label{eq:upperV}
                  c_F\cV(X^\kappa)\log X\ll 1/\kappa+o(1).
\end{equation}
Indeed $1/\cV(X^\kappa)$ is at least the sum of
$\rho(k)/k$ over $k<X^\kappa$. Keep the complete
smooth blocks of our partition within
$[X^{\kappa/2},X^{3\kappa/4}]$ and apply \eqref{eq:local}
with $d=1$ and $H=\psi$. The sum kept is
$c_F(\kappa\log X/4+O(1))+o(1)$. This proves
\eqref{eq:upperV} since $\cV\le1$.

\subsect{A short upper and lower sieve}
Fix $\kappa>0$ small and let $E$ indicate absence of
primes below $X^\kappa$. There are divisor sums
$H_0^-\le E\le H_0^+$ on these primes, with
squarefree support below $X^{\sqrt\kappa}$ and
coefficients $\prec1$, for which
\begin{equation}\label{eq:small}
   \mathbb E(H_0^+-H_0^-)\ll_N\kappa^N\cV(X^\kappa)
                        \qquad(N>0).
\end{equation}
Here and below $\mathbb E$ refers to the independent
model. We give the construction to keep the bad primes
unrestricted.

Remove all primes of $2A\Delta$ by full inclusion--exclusion.
Their product is $X^{o(1)}$. Divide the remaining
primes below $X^\kappa$ into intervals
\[
           [X^{\kappa/2^{i+1}},X^{\kappa/2^i})\qquad (i\ge0).
\]
In each interval $\sum g(p)$ is bounded absolutely,
by Mertens' theorem, and the probability of absence
is bounded below absolutely, since $g(p)\le2/(p+1)$.
Only $O(\log\log X)$ intervals need be considered.
If $m_i$ primes of that interval occur, take the upper
sum
\[
    U_i=\sum_{j=0}^{k_i}(-1)^j\binom{m_i}{j},
              \qquad k_i=2(\lceil\kappa^{-1/3}\rceil+i).
\]
Its excess over absence lies between zero and
$V_i=\binom{m_i}{k_i}$. Use $\prod_i U_i$ for the
upper sum and subtract $\sum_i V_i\prod_{l\ne i}U_l$
for the lower one, multiplying both by the exact
indicator for the bad primes. The inequalities follow
by telescoping. The logarithmic support costs at most
$\sum_i k_i\kappa/2^i+o(1)=O(\kappa^{2/3})+o(1)<\sqrt\kappa$
for small $\kappa$ and then large $X$.
We have $\mathbb E V_i\le C_1^{k_i}/k_i!$ for an
absolute $C_1$ by summing distinct products. Dividing by
the probability of absence in that interval and summing
the factorial tails proves \eqref{eq:small} by independence.
The proof also works for $g(p)=1/p$.

\subsect{Passing to an ordinary sieve}
Let $H_1$ be a nonnegative upper Rosser sum on
$[X^\kappa,X^z)$ with coefficients in $\{0,1,-1\}$.
We may include a nonnegative factor $J_0$ which is
either one or $1-j+\binom j2$ on the number $j$
of distinct primes of exponent in a fixed band above
$z$, endpoints assigned disjointly. Suppose
$H_0^+ H_1 J_0$ transfers and that the total support
of the divisor sums, also with $H_0^-$, is below
$KX^{-\epsilon}$ for some fixed $\epsilon>0$.
In the applications $z$ is bounded above and away from
zero. Then
\begin{equation}\label{eq:tiny}
 \frac1{X\log R}\sum_k h_K(k)\cB_k (H_0^+-E)H_1J_0
                               \ll_N \kappa^N+o(1)
\end{equation}
for every $N>0$. Bound the difference by $H_0^+-H_0^-$
and apply \eqref{eq:expect}. The factors involve disjoint
sets of primes. The expectation of $H_1$ is at most
$\prod_{X^\kappa\le p<X^z}(1+g(p))\ll\kappa^{-2}$
and that of $J_0$ is bounded. Equations
\eqref{eq:small} and \eqref{eq:upperV} give the result.

The replacement leaves the nonnegative weight $EH_1J_0$
on rough integers. We can subtract any transferred weight
dominated by it, provided the difference remains a prime
majorant. The comparison of Section~\ref{sec:reference}
now applies to the whole difference. Repeated primes
can be omitted at fixed $\kappa$ by Section~\ref{sec:transfer}.
In particular we can estimate the gross term with
$\rho=1$ and then subtract a lower bound computed with
that same density.

\section{Switching to the complementary divisor}\label{sec:switch}

The following is the switch of Wu and Peng
\cite[Proposition~3.2]{WP} in our setting. We split
off the small divisors by Type~I first. This will
keep the product in the remaining Type~II sum
above the length of the interval.

\begin{prop}\label{prop:switch}
Let $5/4<\alpha<1.36$ on a compact subinterval.
For small fixed $\epsilon>0$ the divisor sum
\[
           \sum_{\substack{uv\mid k\\
                u\le X^{1/4},\ v\le X^{\alpha-1-\epsilon}}}
                                \lambda_u\mu_v
\]
transfers for divisor bounded coefficients supported on
squarefree products $uv$. We allow a fixed number of
lists and comparisons as in Section~\ref{sec:transfer}.
In particular the marked primes of $u$ and $v$ must be
distinct across both lists. The free multiple $k/(uv)$
is unrestricted.
\end{prop}

\begin{proof}
Put $d=uv$. For $d\le X^{1/2-\epsilon}$
use \eqref{eq:I}. On the rest, in the $\cA$
sum, put $c=F(n)/k$. The exact conditions and weight
are now
\begin{equation}\label{eq:switch}
 dc\mid F(n),\quad c\asymp Y=AX^2/K,\qquad
 f(n/X)\psi(F(n)/(Kc))\log(F(n)/c).
\end{equation}
There is no coprimality condition on $c$.
Use dyadic blocks $N\asymp u$, $M\asymp vc$. Then
\[
 M\prec X^{1-\epsilon},\qquad MN^4\prec X^{2-\epsilon},
       \qquad MN\gg X^{5/2-\alpha-\epsilon}>X^{1+\epsilon}.
\]
Thus \eqref{eq:var} in Appendix~\ref{sec:variance}
applies, with smaller fixed margins. In particular
$J=X/M$ there lies between one and $N$.
Separate comparisons involving $u,v$ by ranks before
collecting the long factor $vc$. The multiplicities
are divisor bounded. To separate $c$ in the smooth
weight of \eqref{eq:switch}, expand in a Fourier series
in $\log(c/Y)$ with a smooth cutoff on a fixed interval
containing the support in its interior. In the variable
$n/X$ the coefficient at frequency $l$, and its first
derivative, are $\ll X^{o(1)}(1+|l|)^{-2}$ by two
integrations by parts. Here $F(Xt)/(AX^2)$ and its
derivatives are bounded on $[1,2]$, with the function
bounded below. By partial summation, \eqref{eq:var}
replaces the divisibility test by $\rho(dc)/(dc)$,
with a power saving in the complete sum. We keep the
weight in $n$ in the resulting expression.

For fixed $n$, use \eqref{eq:local} on $c$ with
$L=F(n)/K$ and $H(y)=\psi(1/y)\log(K/y)$. Divide by
$d$. The unswitched main term on the multiples of
$d$ uses $L=K/d$ and $H(y)=\psi(y)\log(Ky)$.
The two integrals agree by inversion. Each $L$
exceeds a fixed power of $X$, and $\sum_n f(n/X)=X+O(X^{o(1)})$.
Thus summing the errors with divisor weights and a
factor $1/d$ still gives a power saving. This proves
\eqref{eq:trans}.
\end{proof}

\subsect{The upper divisor sum}
For a logarithmic level $D>0$ and primes in
$[X^\kappa,X^z)$ construct $H_1$ by descending
inclusion--exclusion, stopping before the first odd
position $j$ where
\begin{equation}\label{eq:rosser}
              t_1+\cdots+t_{j-1}+3t_j\ge D .
\end{equation}
By the same summation as in \eqref{eq:excess} this
ordinary upper Rosser sum is nonnegative, equals one
on sifted integers and has excess counted by first
refusals with no smaller prime from the range.
Each supported list satisfies
\[
            t_1+\cdots+t_{i-1}+2t_i<D
                         \qquad\text{for every } i .
\]
At even $i$ use $t_{i-1}+2t_i\le3t_{i-1}$.
Given two capacities with sum $D$, put each prime in
the first group if it fits, then in the second.
Failure in both would contradict the last inequality.
This is the factorization used in \cite[\S5.3]{WP}.

For the range of Proposition~\ref{prop:switch}, take
the capacities $1/4,\alpha-1-\epsilon-2\sqrt\kappa$,
put $z=D/2$ and join the small divisor of $H_0^+$
to the second group. All supported divisors are
squarefree. Each assignment is specified by a bounded
number of comparisons at fixed $\kappa$, since all
the primes distributed between the two groups have
exponent at least $\kappa$. The divisor from $H_0^+$
stays intact in the second group. Its primes are smaller
than every prime being assigned, so we never have to
compare them individually. Thus $H_0^+H_1$ transfers.
The support bound of Section~\ref{sec:linear} holds
with room to spare. We evaluate its constant next.

\section{The cost of the Rosser sum}\label{sec:rosser}

We need the classical upper constant in dimension one
\cite[Chapters~11--12]{FI}. We give the argument
on the restricted interval of primes. This keeps track
of the positive terms that can be removed.

\begin{lem}\label{lem:rosser}
Use independent probabilities $1/p$ and $1\le D/z\le3$.
For $H_1$ defined by \eqref{eq:rosser}, at fixed
$0<\kappa<z$,
\begin{equation}\label{eq:constant}
 \limsup_{X\to\infty}
 \frac{\mathbb E H_1}{\prod_{X^\kappa\le p<X^z}(1-1/p)}
                      \le 2e^\gamma z/D ,
\end{equation}
where $\gamma$ is Euler's constant. The estimate
is uniform on compact parameter intervals.
\end{lem}

\begin{proof}
Split the density defining $\omega(t)$ in
Section~\ref{sec:reference} by the parity of the number
of primes. Let $U(t),L(t)$ be twice the parts with
an odd and an even number respectively, zero for
$t<1$. Distinguishing one factor as before gives
\[
  tU(t)=2+\int_1^{t-1}L(v)\dd v,\qquad
  tL(t)=\int_1^{t-1}U(v)\dd v\qquad (t\ge1)
\]
with zero integrals up to $t=2$. Put
$J(t)=t(U(t)-L(t))/2$. Then $J=1$ on $[1,2]$ and
\[
             (t-1)J(t)=\int_{t-1}^t J(v)\dd v\quad(t\ge2)
\]
by differentiation and evaluation at two. A first zero
is impossible and $J'(t)=-J(t-1)/(t-1)$ for $t>2$.
Hence $U>L$. Also $U$ is decreasing and $L$ nondecreasing
on $[1,\infty)$. Indeed for $t>2$,
$tU'=L(t-1)-U(t)$ and $tL'=U(t-1)-L(t)$ give
strict signs just to the right of two. At any first
failure monotonicity up to that point would give
$L(t-1)\le L(t)<U(t)\le U(t-1)$, still giving strict
signs.
They have the same limit, as $J$ is bounded.
It equals $e^{-\gamma}$, since
\[
  1+\int_1^\infty \omega(t)e^{-st}\dd t
       =\exp\left(\int_1^\infty e^{-st}\frac{\dd t}t\right)
                       \qquad(s>0)
\]
by the series of unordered products. Multiply by $s$
and let $s\downarrow0$, using
$\int_s^\infty e^{-t}\dd t/t=-\log s-\gamma+o(1)$
by parts and $\Gamma'(1)=-\gamma$.

Write $A_1(s)=e^\gamma U(s)-1$ for $s\ge1$ and
$B_1(s)=1-e^\gamma L(s)$ for $s\ge0$. Both are nonnegative.
The derivatives of $sA_1(s),sB_1(s)$ are
$-B_1(s-1),-A_1(s-1)$ on $s>1,s>2$ respectively.
Integrate from $D/z$ to $D/\kappa$, drop the
nonnegative terminal terms and substitute $s=D/t$.
This gives
\begin{align*}
 A_1(D/z)&\ge\int_\kappa^z\frac zt B_1(D/t-1)\frac{\dd t}t
                                                &&(D/z\ge1),\\
 B_1(D/z)&\ge\int_\kappa^z\frac zt A_1(D/t-1)\frac{\dd t}t
                                                &&(D/z\ge2).
\end{align*}

By Mertens' theorem and \eqref{eq:rosser}, the limiting
excess over one on the left of \eqref{eq:constant}
is the sum over first refusals of the integrals
\[
     \int_{\kappa<t_j<\cdots<t_1<z}
        \ind_{\text{first refusal at }j}
             \frac z{t_j}\prod_i\frac{\dd t_i}{t_i}.
\]
Indeed the specified primes occur and no prime below
the last occurs in the sifting interval. The ratio of
sifting products gives $z/t_j$. There are boundedly
many lengths at fixed $\kappa$, and the boundaries give
the asserted uniformity by approximation with boxes.
In the first integral inequality a refusal gives
$B_1(D/t-1)=1$ off the boundary. After a successful
test continue by the second inequality with $D-t,t$
in place of $D,z$. After that step the first inequality
is again available. The successive ratios telescope,
so the sum is at most $A_1(D/z)$. Finally
$U(s)=2/s$ on $[1,3]$. This proves \eqref{eq:constant}.
\end{proof}

\subsect{Three uses of the constant}
In the ordinary sequence $\rho=1$, the normalized
expectation of \eqref{eq:expect} has prefactor
$\alpha\log X+O(1)$ and local densities $1/p$.
Use $H_0^+$ to majorize $E$, apply \eqref{eq:small}
and then Lemma~\ref{lem:rosser}. Mertens' theorem gives
$\prod_{p<X^z}(1-1/p)\sim e^{-\gamma}/(z\log X)$.
After \eqref{eq:tiny} and comparison with ordinary
integers, the gross bound, as $\kappa$ decreases to
zero, is therefore $2\alpha/D$ times the limiting
expectation of $J_0$, with $D$ also taken in the limit.

First, throughout $X^{19/20}/2\le K\le2X^{1.36}$
use $D=1/4,z=1/10,J_0=1$. The supported divisors
of the two sieves together have exponent at most
$1/4+\sqrt\kappa$, so Type~I suffices. We obtain the
uniform bound
\begin{equation}\label{eq:LS}
                   \frac1{X\log R}\sum_p h_K(p)\cA_p
                            \le 8\alpha+o(1).
\end{equation}
Second, above $5/4$ use the capacities at the end of
Section~\ref{sec:switch}. Sending $\kappa$ and then
$\epsilon$ to zero gives
\begin{equation}\label{eq:tail}
   G(\alpha)=\frac{2\alpha}{\alpha-3/4},\qquad
   \mathcal L(v):=\int_{5/4}^v G(\alpha)\dd\alpha
          =2(v-5/4)+\frac32\log(1+2(v-5/4)).
\end{equation}
This is the tail in \cite[(5)]{WP}.

\subsect{An increased level below the switch}
For $5/21<a_0<1/4$, with the margins of \eqref{eq:pars},
take $z=a$ and use the two capacities $b,C-2\sqrt\kappa$,
with sum $D$. For small margins $1<D/z<3$ and $D/3<a$.
If the first group in the assignment at the end of
Section~\ref{sec:switch} has exponent below $a$, we
can apply Type~I to the whole divisor, including the
small sieve, since $a+C=D_0$. Otherwise use that group
as the short variable in Type~II and put the rest of
the divisor and the free multiple on the long side.
All conditions on the assignment are separated by the
comparisons of Section~\ref{sec:transfer}. As before,
the divisor from $H_0^+$ goes wholly into the second
group. The marked primes are distinct, and the free
multiple can contain any of them.

Following \cite[\S5.3]{WP}, take $J_0=1-j+\binom j2$
where $j$ counts the distinct prime factors with
exponent in $[a,b]$. For a term with one or two such
marked primes select one as the short variable of
Type~II. All other factors go into the long variable.
For two marks, enforce distinctness by ordering. These
primes lie outside both sifting intervals. The total
support is short enough for \eqref{eq:expect} since
in the limit $\alpha-(b+C)-2b=3\alpha-7/2>0$.
In the ordinary sequence the expectation of the mark
is $1-\lambda+\lambda^2/2+o(1)$, where $\lambda=\log(b/a)$,
by Mertens' theorem and $\sum_{p\ge X^a}p^{-2}=o(1)$.

\subsect{Subtracting a family of triples}
Use decreasing prime exponents $t>u>z'$ and require
\begin{equation}\label{eq:omit}
 0<z'<u<t<D/3,\quad t+u+3z'>D,\quad
      \{t+u,t+z',u+z'\}\cap(a,b)\ne\varnothing .
\end{equation}
These give first refusals at three. We have $z'>D/9$.
Require also that the remaining factor have no prime
of exponent below $z'$, and restrict to squarefree
integers. Count these triples with multiplicity and
multiply by $J_0$. Since $E=1$ on them, the result
is dominated by the excess of $EH_1J_0$ over the
prime indicator, by the first refusal identity.
It transfers. List all prime factors as in the proof
of Lemma~\ref{lem:mark} and take the first successful
pair in \eqref{eq:omit} as the short factor.
All other tests, including which factors contribute to
$j$, are permitted. There are boundedly many factors
as $z'>D/9$. This justifies subtracting the count
in the reference sequence before comparison with the
ordinary integers.

Set the margins equal to zero and put $D_*=b+C=1/2+b-a$.
Write $\mathcal B_\alpha$ for \eqref{eq:omit} with
$D=D_*$. A successful pair gives $2z'\le b$ and
$t+u+z'\le b+D_*/3<b+1/5$. Hence
$T'=\alpha-t-u-z'\ge4z'$ and $T'-b\ge2z'$ on this
range. Bound $J_0$ below by $1-j$, applying
\eqref{eq:omega} first to the remaining rough group,
then with an additional prime of exponent in $[a,b]$.
This proves the bound, using a slightly smaller lower
constant than in \cite[(14)]{WP},
\begin{align}
 G(\alpha)&=\frac{2\alpha}{D_*}(1-\lambda+\lambda^2/2)
     -\alpha(L_*-B_*\lambda)\mathcal I(\alpha),\label{eq:last}\\
 \mathcal I(\alpha)&=\iiint_{\mathcal B_\alpha}
         \frac{\dd t}{t}\frac{\dd u}{u}\frac{\dd z'}{(z')^2}.
                                                    \notag
\end{align}
Here the subtracted coefficient is positive.

\subsect{The limiting measure}
Together \eqref{eq:exact}, \eqref{eq:semiprimes},
\eqref{eq:large}, \eqref{eq:Gmid}, \eqref{eq:last}
and \eqref{eq:tail} specify $G$. Remove small neighbourhoods
of all the junctions and breaks of the test function in
\eqref{eq:domination}, using \eqref{eq:LS} on the blocks
meeting them. Their total cost is bounded by an absolute
constant times their total length times the supremum of
the test, up to $o(1)$. On compact interiors use the
upper value of the test in each block. Sum first as
$X\to\infty$ with mesh $\log R/\log X$, then let
$\kappa$ and the remaining margins decrease to zero.
The integral domains have boundaries of measure zero
and the displayed bounds are bounded on their ranges.
Finally shrink the removed neighbourhoods. This proves
\eqref{eq:domination}.

\section{Integer bounds for the integrals}\label{sec:certificate}

The proof of \eqref{eq:need1} and \eqref{eq:need2}
uses two files with integer computations.
\begin{center}
\texttt{triangle-v2\_boxes.cpp}\qquad
\texttt{triangle-v2\_checks.py}
\end{center} Compile the first with
\texttt{g++ -O3 -std=c++17} on a target supporting
\texttt{unsigned \_\_int128} and run the executable.
The second runs with Python~3 and no additional packages.
Keep assertions enabled in both. The following description
specifies the bounds, including the treatment of the
endpoints where the formulas change.

\subsect{The two longer lists}
For $j=5,7$ divide $[1/15,1]$ at
\[
  e_i=\frac{16m^2+14i(cm+(16-c)i)}{240m^2},
       \quad 0\le i\le m,\qquad
       (m,c)=(256,8),\ (96,4),
\]
respectively. Enumerate cells in decreasing order with
repetition. Use units $1/L$, $L=240m^2$, on the $x_i$
axis and $1/(3L)$ on the $d$ axis. At each step maintain
the lower and upper subset sums, adding the new endpoint
to each old sum. Use the interval rules of
Section~\ref{sec:long}. For the minimum in
\eqref{eq:lower}, take each subset of the prefix and
its complement with the duplicate added, trying either
side as the removable group. These are all assignments.
For a required success we may first apply the weaker
necessary condition that the total including the
duplicate not exceed $2+3d/2$. Discard the branch when
the interval becomes empty. All subsequent prefixes can
only shorten it.

For a new cell $[x,y]$ of multiplicity now $r$, multiply
the running volume by an upper bound for
$r^{-1}\int_x^y\dd t/t$. Use the trapezoid
$(y^2-x^2)/(2xyr)$ by convexity, rounded up in units
of $2^{-40}$. Round the volume up after each step in
units of $2^{-62}$. At a leaf multiply by $l/u$ of
\eqref{eq:box} and again round up. The program uses
unsigned 128-bit intermediates for products of the
scaled volumes. All coordinate sums and comparisons
fit signed 32-bit integers since there are at most
eight entries and $L\le240\cdot300^2$. The assertions
bound the accumulated volume. Here are the totals
before and after multiplying by $(109/200)(130/147)$,
in units of $2^{-62}$.
\[
 \begin{array}{c|r|r|r}
    j&\text{leaves}&\text{volume with }l/u
                       &\text{upper bound for }\int G_j\\\hline
    5&251926052&12803212082536267&6170799837059147\\
    7&169048453&2748523458863572&1324713517418260
 \end{array}
\]

\subsect{Elementary functions}
The Python program uses $S=7\,770\,000\,000\,000$
as its scale, rounding up for upper bounds and down
for lower bounds. For positive logarithms reduce ratios
to $[1,2]$ by doubling. On this interval use the midpoint
and trapezoid rules for $1/t$ on the $M=100000$ equal
cells. On a partial cell use the two endpoint heights.
The same tables give $\Lp$ by returning zero for ratios
at most one.

To bound $\Phi(t)=t\omega(t)$ start with $\Phi=1$
on $[1,2]$. Over $[i/M,(i+1)/M]$ for $i\ge2M$,
the increment of $\Phi$ lies between the two bounds
for $\omega$ on the cell one unit earlier, divided by
$M$. For bounds on $\omega$ use the lower value of
$\Phi$ at the left endpoint divided by the right
endpoint, and vice versa. This gives bounds through
five. On $[2,3]$ the inequality $\omega\ge1/2$ follows
also from $\log(t-1)\ge(t-2)/2$. The checks in
\texttt{buchstab} give \eqref{eq:omega} on the remaining
finite ranges. The bounds on $[4,5]$ propagate one
unit at a time by $t\omega(t)=k\omega(k)+
\int_k^t\omega(s-1)\dd s$ for $k\le t\le k+1$.

\subsect{Upper sums on the first two ranges}
The outer variable is $a=\alpha-1$. Split each interval
between successive junctions, including those in
\eqref{eq:wtable} and $0.21$, into $\lceil54000\,\ell\rceil$
cells for length $\ell$. Round the division points down
in units of $1/S$. Below we use real notation for the
quantities enclosed by the program. Let $[x,y]$ be such
a cell. The quantities $b,C$ decrease with $a$.
Use subscripts $-,+$ for outward lower and upper bounds
from the two ends of the cell.

In \eqref{eq:semiprimes} use 720 equal cells for $s$,
integrating $1-s$ exactly. Bound $b+h_+s$ from both
ends using separate bounds on $b$ and $h_+$.
In \eqref{eq:large} the first term is at most
$\Phi((1+y)/b_-)$, evaluated by rounding the argument
up. Put $t=(1-v)b+vC$, $0\le v\le1$, and use
720 equal cells for $v$. Bound $t$ by $t_-,t_+$
from the two convex combinations of endpoints. In the
mark, enclose $s=v(C-b)/(2a)$ directly. With $w_-$
the resulting lower bound, a lower bound for the
subtracted integrand in $\dd v$ is
\[
       (C_--b_+)
       \frac{(1+x)\Phi((1+x-t_+)/b_+)\,w_-}
                         {t_+(1+y-t_-)} ,
\]
where the argument of $\Phi$ is rounded down.

For \eqref{eq:paircost} take $a=y$ in $aJ$,
rounding $b$ down there. This decreases $d$ and hence
increases the expression in \eqref{eq:Jvalue}. Divide
by $x$ for an upper bound on $J$. Use $c(y)$ and bound
$L_w$ from below. In the increasing mark put
$h=1+y-4b_-$ and use the smaller interval $(b_+,C_-]$.
Writing $w_0'=\min(C_--b_+,h/2)$ gives the lower bound
\[
 \frac{w_0'-b_+\log(1+w_0'/b_+)}{h}
           +\frac12\Lp\frac{C_-}{b_++h/2}.
\]
Round $h/2$ down in the first term and up in the second.
The other marks use just logarithms, with the smaller
cutoff $(1+x)/4$ for the last.

For \eqref{eq:triplecost} put $z=a u$, $d=r/a$.
Replace $d$ by a lower bound $d_0$ at $y$. This
enlarges the domain and increases both masses in
\eqref{eq:areas}, since $b/a=1+d$ and $C/a=1+3d/2$.
On a cell $[u,v]$ in this normalized variable, use
$\max(u,1+d_0-v)$ for the first normalized lower
endpoint. For the second region use
\[
 \Lp\frac{1}{1+3d_0/2-v}
      \ \Lp\frac{1-u}{\max(u,1+3d_0/2-2v)}
\]
when $2u<1$ and $2v>3d_0$, and zero otherwise.
For $L_A$ use
\[
  \log(1+d_0)+\Lp\frac{1+d_0-v}{\max(v,1-u)} .
\]
Apply each improvement to $l_A,h_A$ only if its test
holds at $d_0,v$. For the extra term in $L_B$,
use $q_0/a\ge\max(u,1+3d_0/2-2v)$ and take $v$
in the upper endpoint $1-v$. The resulting lower
bound uses monotonicity in $q_0/a$ and $d$. Take
1280 cells between $d_0$ and one and integrate the
factor $1/u^2$ exactly. Use $(1+x)/x$ for the remaining
prefactor.

\subsect{Gross sum and subtraction}
In \eqref{eq:last} bound the gross term at the right
endpoint using a lower bound for $\lambda$. The function
$1-\lambda+\lambda^2/2$ decreases for $\lambda\le1$.
To lower-bound the subtraction, split $[5/21,1/4]$
into 160 equal intervals with division points rounded
down as above. For one interval $[x,y]$ use the common
band $[y,b_-]$, and $D_-,D_+$ bounding $D_*$ at the
right and left ends. For $n=3800$ take
\[
 (i-1)/n<t<i/n,\qquad (j-1)/n<u<j/n,
                  \qquad j<i,\qquad i/n\le D_-/3 .
\]
Use the inner interval
$((D_+-(i+j-2)/n)/3,(j-1)/n)$ for $z'$.
If all $t+u$ are in the band, keep this interval.
Otherwise intersect it with the union of
\[
 \left(y-\frac{i-1}n,b_--\frac in\right),\qquad
 \left(y-\frac{j-1}n,b_--\frac jn\right).
\]
Round inward and count overlap once. A retained
component $(l,h)$ contributes at least
$(1/l-1/h)/(ij)$, by the upper endpoints for $t,u$.
The factor $\alpha(L_*-B_*\lambda)$ is bounded below
at $x$ with $\lambda$ rounded up.

\subsect{Totals}
For the weighted integral use $1/(1+x)-1/w_0$ on
each positive cell, $7/8-1/w_0$ on both longer lists,
and $4/5-1/w_0$ on the subtraction. The following
entries are upper bounds in units of $1/S$ for
positive terms and a lower bound for the subtraction.
\begin{center}
\begin{tabular}{lr}
\toprule
Part & Integer\\
\midrule
Through $17/16$ & 581315612997\\
Through $8/7$ & 1721641941520\\
Through $1+5/21$, excluding lengths five and seven & 3631073323531\\
Through $5/4$, before longer lists and subtraction & 4070128772220\\
Longer lists & 12628816995\\
Subtraction & 8571263354\\
\midrule
Upper bound for $\int_1^{5/4} G$ & 4074186325861\\
Upper bound for $\int_1^{5/4}(1/\alpha-1/w_0)G$ & 533610055027\\
\bottomrule
\end{tabular}
\end{center}
The Python program uses the two final numerators of
the C++ table above, each with denominator $2^{62}$.
They can be checked against the sixth field of each
line of the C++ output. The totals imply
\eqref{eq:need1} and \eqref{eq:need2}. For the portion
after $8/7$, subtract the cumulative numerator at $8/7$
from the final one and add one unit to allow for rounding
up at the earlier point.
The last assertions in the program check the five
lower bounds of Theorem~\ref{th:main} using the rounded
constant $0.5244$, and the primitive bound using $0.06868$.

\section{Returning to the quadratic values}\label{sec:conclusion}

We start with a sequence as in Section~\ref{sec:mass}.
Pass to a subsequence on which $v$ tends to $v_0$.
Let $v_0<u<1.36$. By \eqref{eq:total},
\eqref{eq:domination} and \eqref{eq:tail},
\[
 \liminf_{X\to\infty}\nu_X((u,\infty))
        \ge 1-\int_1^{5/4}G(\alpha)\dd\alpha-\mathcal L(u).
\]
Here $\mathcal L(u)$ denotes the function in \eqref{eq:tail}.
All primes counted exceed $(2T)^v$ for large $T$,
since $\log X/\log T\to1$. A single index in the
rescaled problem contributes at most
$f(n/X)\log F(n)/(X\log X)\le(2+o(1))f(n/X)/X$.

To pass to a proportion of indices, take a fixed smooth
minorant of the unit interval with integral $1-\epsilon$,
between zero and one. Transport it to the interval in
the variable $n/X$ and divide by its new integral.
This gives a permitted $f$, since the interval has
length $X^{-o(1)}$. If necessary remove at most two
indices at the ends first. The unweighted proportion is
at least $1-\epsilon$ times the lower bound for the
weighted one, up to $o(1)$. Now let $\epsilon$ decrease
to zero and $u$ decrease to $v_0$. We obtain
\begin{equation}\label{eq:lowerfinal}
  \liminf D_F(\mathcal N,v)\ge
        \frac12\left(1-\int_1^{5/4}G(\alpha)\dd\alpha-\mathcal L(v_0)\right)
                   >0.2378-\mathcal L(v_0)/2
\end{equation}
in the original notation, by \eqref{eq:need1}.
This contradicts any sequence of failures of
\eqref{eq:main}, since its right side is continuous.
This proves Theorem~\ref{th:main}.

\subsect{Proof of Theorem~\ref{th:zero}}
Assume assertion~1. A primitive prime at index $n$
in the original sequence must be at least $n$, since
otherwise it would divide $F(n-p)$. In particular it
exceeds $X=T/q$ in our calculation. For assertion~2
we can thus count all incidences of primes $>X$.
In the weighted count, divided by $X$, this is
$\int\alpha^{-1}\dd\nu_X$. Use
\[
           1/\alpha\le 1/w_0+(1/\alpha-1/w_0)_+ .
\]
By the equality part of \eqref{eq:total}, the limit
superior is bounded by
\begin{align}
  \frac1{w_0}+0.06868+
       \int_{5/4}^{w_0}\frac{2(1-\alpha/w_0)}{\alpha-3/4}\dd\alpha
    &=\frac{1-\mathcal L(w_0)}{w_0}+0.06868
                 +2\log(1+2(w_0-5/4))\notag\\
    &<0.8234 .                                  \label{eq:primitive}
\end{align}
For the unweighted upper bound, count each index
in the deficit of the smooth minorant at most once.
This costs at most $\epsilon+o(1)$ in the proportion.
Letting $\epsilon\downarrow0$ proves assertion~2,
again by the sequence argument. Assertion~2 implies
assertion~3 by taking $q=1$ and the whole interval.

Conversely, suppose assertion~1 fails. Choose fundamental
discriminants $D$ and real zeros $\beta$ with
$\lambda=(1-\beta)\log|D|\to0$. Then $|D|\to\infty$,
by nonvanishing at one for every fixed character.
Put $T=|D|^{1/\sqrt\lambda}$, so $|D|=T^{o(1)}$ and
$(1-\beta)\log T\to0$. For $F(n)=n^2-D$ we have,
uniformly for fixed $\epsilon>0$ and $T^\epsilon\le Y\le4T$,
\begin{equation}\label{eq:depleted}
                   \sum_{Y<p\le2Y}\rho(p)\log p=o(Y).
\end{equation}
Indeed, use a smooth nonnegative majorant of $(1,2]$
in \eqref{eq:zeros}. The zero $\beta$ contributes
$-Y^{\beta-1}\widehat\phi(\beta)=-\widehat\phi(1)+o(1)$,
cancelling the prime number theorem main term. All
other real zeros have the helpful sign, and the nonreal
zeros were bounded without assertion~1.

Sum \eqref{eq:depleted} on dyadic blocks and use
$\rho(p)\le2$ below $T^\epsilon$. Then send $\epsilon$
to zero to get $\sum_{p\le4T}\rho(p)(\log p)/p=o(\log T)$.
In counting over $T<n\le2T$ the rounding costs $O(T)$
in logarithmic weight by the prime number theorem.
The same is true of higher powers since
$\rho(p^j)\ll1$ absolutely for fundamental $D$.
At odd $p\mid D$ we have $p^2\nmid D$, and at two
the valuation is at most three. For each prime
$p\ll T$ the total rounding cost over its powers
is $O(\log T)$.

Thus $(2+o(1))T\log T$ comes from primes $>4T$.
At most one occurs per index, it contributes at most
$(2+o(1))\log T$, and it is primitive because
$(n-j)(n+j)$ is prime to it for $1\le j<n\le2T$.
Consequently a proportion tending to one carry a
primitive prime. In fact for each fixed $0<\epsilon<1$
the proportion with $\pp(n^2-D)>n^{2-\epsilon}$
tends to one, since a failure loses at least
$(\epsilon-o(1))\log T$ in the count. This contradicts
assertion~3, completing the proof.

\subsect{The upper bound and the squarefree restriction}
Apply OpenAI \cite[Theorem~1]{OAI}, or
\cite[Theorem~1.1]{Banks}, to $\chi_D$, real primitive
nonprincipal of conductor $|D|\ge3$. Assertion~1 follows,
so the upper bound in Theorem~\ref{th:prim} holds.
For fixed $F$ dyadic summation of the strict bound
in \eqref{eq:primitive} gives the stated limit superior.
For this last conclusion the fixed-field version of
Lemma~\ref{lem:primes} also suffices.

For Corollary~\ref{cor:squarefree} use the sequence
argument in the original variables. Fix $y$ and refine
the progression by imposing the exclusions $p^2\nmid F(n)$
for $p\le y$ and for all $p\mid2A\Delta q$. This gives
a union of classes of modulus dividing
$q\prod_{p\le y\ {\rm or}\ p\mid2A\Delta q}p^2=T^{o(1)}$.
At least one class is permitted by the local condition
and the Chinese remainder theorem applied to $F(qj+c)$.
On each such class the bounds
\eqref{eq:lowerfinal} and \eqref{eq:primitive} hold
uniformly, since a sequence of worst classes still has
subpower modulus.

All other primes are good and prime to the enlarged
modulus. In each retained class the excluded fraction
from $y<p\le T^{2/3}$ is $O(1/y)+o(1)$ by counting at
most two roots modulo $p^2$, with $O(T^{2/3})$ rounding
against $T^{1-o(1)}$ indices. Larger square divisors
account for $T^{2/3+o(1)}$ indices even in the full
dyadic interval by Section~\ref{sec:transfer}.
Average over the permitted classes and then let
$y$ tend to infinity. This leaves both strict margins
intact and proves the corollary.

\appendix
\section{Quadratic forms and a kernel estimate}\label{sec:bases}

We give a proof of Proposition~\ref{prop:input}.
The main ingredients are the kernel estimate of Grimmelt
and Merikoski \cite[Theorem~1.1]{GK} and the representation
of the two divisibility tests by projective points
in \cite[\S\S3, 6--9]{Sectors}. We only need a power
saving. This permits pointwise divisor bounds in the
counts of returns. For Type~I we keep the original divisor
$k$ even when $k$ is much larger than $X$ and use a
kernel with unequal column scales.

Throughout the appendix write $A_1\prec A_2$ if
$|A_1|\ll_\eps X^\eps A_2$ for every $\eps>0$.
All sizes, levels and supports of integer parameters are
polynomial in $X$. Write $G=\SL_2(\R)$, $\Gamma=\SL_2(\Z)$
and $\norm{g}$ for the Frobenius norm. Normalize Haar
measure so that $\Gamma\backslash G$ has volume one.

\subsect{Bases with subpower height}
We adapt the construction in \cite[Lemma~2.1]{Neighbors}.
For an integral binary quadratic form $Q$ put
$[v,z]_Q=Q(v+z)-Q(v)-Q(z)$. For every $k>0$ and
$k\mid F(n)$ we want bases $\gamma=(v,z)\in\Gamma$
and forms $Q$ of discriminant $\Delta$ with
\begin{equation}\label{eq:basis}
           Q(v)=k,\quad [v,z]_Q=2An+B,\quad
                       Q(z)=A F(n)/k .
\end{equation}
For $k=Q(v)>0$ the two finite tests
\begin{equation}\label{eq:finite}
             [v,z]_Q\equiv B\bmod 2A,\qquad A\mid Q(z)
\end{equation}
give an integral $n$ and $k\mid F(n)$ by the discriminant
identity. Changing $z$ to $z+Ajv$ changes $n$ to $n+kj$.

There is a list of $\prec1$ forms with coefficients
$\prec1$, and nonnegative smooth weights $\xi_Q(v)$ of
degree zero, giving total weight one on the representations
of each $k,n$ in \eqref{eq:basis}. The number of
representations on the supports is $\prec1$.
There $v=(t,u)^t$ and
\begin{equation}\label{eq:orient}
   u\asw |v|\asw\sqrt k,\quad
   |z|\prec(1+|n|)/\sqrt k,\quad
              |z_2/u-An/k|\prec 1/k .
\end{equation}
All fixed order derivatives on unit directions cost $\prec1$.

Indeed on the lattice with oriented basis
$(\sqrt k,0)^t,(An/\sqrt k,1/\sqrt k)^t$ the form
$[1,B,AC_0]$, in coefficient notation, has precisely the
three coefficients in \eqref{eq:basis}. Thus its values
at nonzero lattice points are nonzero integers.
The shortest vector has length bounded below by the
reciprocal of a polynomial in $2+\htF(F)$, and above
absolutely by Minkowski's theorem. Complete it to
an oriented basis and reduce the other vector along it.
Both lengths and the inverse matrix are polynomially
bounded in the height. The form in this basis has
polynomially bounded integral coefficients.
Take all such forms without duplicates. By allowing
rotations of the reduced basis through multiples of
$\pi/2$, we get a representation with $u\ge b_0\sqrt k$
and $|v|\le b_1\sqrt k$, where $1/b_0,b_1\prec1$.
Here and in choosing the list we can use fixed
polynomials in the height.

Choose a smooth bump $\xi(w)$ between zero and one,
one on $w_2\ge b_0$, $|w|\le b_1$, supported on
$w_2\ge b_0/2$, $|w|\le 2b_1$ with derivatives $\prec1$.
For $Q(w)=1$ set
\[
  Z_Q(w)=\sum_{Q'}\sum_{\substack{U\in\Gamma\\Q'\circ U=Q}}\xi(Uw).
\]
On the support of $\xi$ only matrices $U$ of size
$\prec1$ can contribute. Complete $w$ by the column
$w_*$ with determinant one and $[w,w_*]_Q=0$.
This linear system has determinant of modulus two,
so both this basis and its inverse are of size $\prec1$.
The same is true of the corresponding basis at $Uw$
when $\xi(Uw)\ne0$, and $U$ takes one to the other.
The bound also holds in a slightly larger region.
Use
\[
  \xi_Q(v)=\xi(w)\,\theta(Z_Q(w)),\qquad
  w=v/\sqrt{Q(v)}
\]
for a smooth bounded nonnegative $\theta$ equal to $1/t$
for $t\ge1$. Extend by zero off $Q(v)>0$.
On unit directions in the support $Q(v)$ is bounded
below by $1/(4b_1^2)$. This proves the derivative bounds.
Any two solutions of \eqref{eq:basis} differ by a unique
such change $U$, and conversely each change counts one.
The common denominator is at least one, proving the
normalization. Finally use $z=(z_2/u)v-(1/u,0)^t$ in
the polar form to get \eqref{eq:orient}.

For later use the number of matrices $U\in\Gamma$ of
norm $\le X^{O(1)}$ with $Q\circ U=\pm Q$ is $\prec1$.
For positive definite $Q$ its eigenvalues and their
reciprocals are $\prec1$, by the determinant and height
bounds, so each such matrix has size $\prec1$.
In the indefinite case the determinant-one isometries
preserve each null line and act there by reciprocal
real scalars. Positive logarithms of absolute values
are separated by at least $\log((1+\sqrt5)/2)$, by the
integral trace of the quotient. Up to sign and inversion
this counts the matrices through their eigenvalues,
giving $O(\log X)$. Allowing the negative sign on the
form adds at most one coset, taking quotients of
polynomial size.

For an integer $l\ge1$ let $\proj_l$ be the projective
line over $\Z/l\Z$, represented by primitive columns up
to unit multiples. Write
\[
      Y_l=\{[v]_l:Q(v)\equiv0\bmod l\},\qquad y_l=\ind_{Y_l}.
\]
It has size $|Y_l|\prec1$. On a prime power use the two
affine charts and the argument of \eqref{eq:bad} for
each of the two dehomogenized polynomials. Their outer
coefficients are nonzero by irreducibility. Then use
the Chinese remainder theorem. Two primitive columns represent the same point
if and only if their determinant is zero modulo $l$,
by completion to a basis.

\subsect{Kernel on a finite action}
Let $\Gamma$ act on a finite set through reduction modulo
an integer $q$, with $-I$ acting trivially.
Use counting measure in the inner product.
For $g=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)$
put
\[
 \norm{g}_R^2=a^2+(b/R)^2+(cR)^2+d^2,\qquad
 \cR_{Z,R}(x)=
   \sum_{\substack{\gamma\in\Gamma\\\norm{\gamma}_R\le c_1 Z}}
       \frac{\langle\gamma |x|,|x|\rangle}{\norm{\gamma}_R},
\]
where $|x|$ denotes entrywise absolute values of a vector
and $c_1$ is a sufficiently large fixed constant. We use
the estimate for smooth weights $H$ on $G$ of either
of the following kinds, with uniformly bounded derivatives
through order ten in the indicated scaled coordinates.
Here the weights are restrictions of smooth functions in
the four entries on a neighbourhood of the scaled support.
\begin{enumerate}
\item Support on $\norm{g}\asymp\sqrt Y$, in entries
scaled by $\sqrt Y$. Use $R=1$.
\item Support on columns of lengths $\asymp\sqrt K$
and $\asymp Y/\sqrt K$, in the columns scaled by these
respective sizes. Use $R=Y/K$.
\end{enumerate}
Here $Y$ tends to infinity. For $Z_1,Z_2\ge1$ and
$P$ projection onto the invariant vectors,
\begin{align}
  &\sum_{\gamma\in\Gamma}H(\gamma)\langle\gamma x,y\rangle
         -\langle Px,y\rangle\int_G H(g)\dd g
          \notag\\
  &\hspace{10mm}\prec
  \sqrt Y\left(1+\frac{Y}{Z_1Z_2}\right)^{1/4}
       \sqrt{\cR_{Z_1,R}(x)\cR_{Z_2,1}(y)} .
                                                   \label{eq:kernel}
\end{align}

Here is the passage from \cite[Theorem~1.1]{GK}.
For each orbit embed the action into the regular action of
$\Gamma/\Gamma_q^\pm$, where
$\Gamma_q^\pm=\{\gamma\in\Gamma:\gamma\equiv\pm I\bmod q\}$.
Send each point to the indicator of the corresponding left
coset of its stabilizer in the finite group, divided by the
square root of the coset size. This is an isometry preserving
the action, entrywise absolute values and the projection
onto invariants. In this regular copy choose representatives
$\sigma_i$ for the group elements. The matrices carrying
$i$ to $j$ are $\sigma_j\Gamma_q^\pm\sigma_i^{-1}$.
These are the kernel arguments for the two point lists
$\sigma_j^{-1}$ and $\sigma_i^{-1}$. Use the principal
character on $\Gamma_q^\pm$. Since $-I$ acts trivially,
replacing $H(g)$ by $(H(g)+H(-g))/2$ would leave both
terms on the left unchanged, even for an oriented weight. The covolume is the order of
the finite group, giving the indicated projection.
For either return
kernel the quantity subtracted in the quadratic form
on the original vector is a positive
constant times the squared modulus of the sum of its
coordinates. Drop it first, then take absolute values.
The pointwise bound on the new kernel is
$\ll\ind_{\norm{g}_R\ll Z}/\norm{g}_R$ at parameter $Z^2$.
Use parameters $X_1=Z_2$, $X_2=Z_1$ and
$X_0=\max(1,A'D'/(Z_1 Z_2))$ for the chart scales
$A',D'$ of $a,d$ below. We use $\theta\le1/4$ for
congruence subgroups.
Sum over orbits by Cauchy's inequality.

To check the scales in that theorem, in case 2 rotate on
the left to have $|a|,|c|\asymp\sqrt K$ and
$|d|\asymp Y/\sqrt K$. This uses a fixed finite cover
and smooth partition, since the two normalized columns
have lengths bounded above and below. In case 1 one can
rotate on both sides to have $|a|,|c|,|d|\asymp\sqrt Y$.
For any nonzero normalized matrix, first rotate the columns
so neither is zero and then rotate on the left. Compactness
on the normalized shell gives a finite cover. Subdivide
into dyadic pieces. The fourth entry $b=(ad-1)/c$ in its
scaled coordinate has uniformly bounded derivatives in
the other three scaled coordinates on these charts.
The product of the scales of $a,d$ is comparable to $Y$,
and the ratios $|a|/|c|$, $|d|/|c|$ are comparable
to $1,R$. The first ratio is for the output and the
second for the input. Fixed rotations are absorbed into
the point lists, conjugating return matrices on the
corresponding side. We only rotate a side with ratio comparable to one,
where this preserves comparability of the norm. Bounded
overlap and bounded scaled derivatives on the charts
allow the smoothness parameter of \cite[Theorem~1.1]{GK}
to be fixed, dividing by a fixed constant if necessary.
This proves \eqref{eq:kernel}.

We can allow all fixed-order derivatives to be $\prec1$,
by division by a subpower bound for the required finite
list. If the support scales are only specified up to
factors $X^{o(1)}$, split the lengths dyadically with
smooth cutoffs and apply the estimate at the actual
scales. This replaces $K,Y,R$ by values differing by
factors $X^{o(1)}$ and costs $\prec1$ in the number
of terms and the derivative bounds. In particular
the new input norm is comparable to the old one up to
such factors. In the applications we allow a factor
$X^{o(1)}$ in the norm cutoff of each return sum,
which the following dyadic estimates absorb.

\section{Returns to roots and the Type I estimate}\label{sec:returns}

We first bound the output returns in \eqref{eq:kernel}.
There are $O(U^2)$ matrices of norm at most $U$ in
$\Gamma$, by summing $O(1+U/|v|)$ completions of
each possible first column. In particular
\begin{equation}\label{eq:basicR}
      \cR_{Z,1}(x)\ll Z\norm{x}_2^2 .
\end{equation}

\begin{lem}\label{lem:out}
For any positive integer $h\prec1$,
\begin{align}
  \sum_{d\le D}\cR_{D,1}(y_{hd})&\prec D,\notag\\
  \sum_{d,e\le D}\cR_{D^2,1}(y_{hd}\otimes y_{he})&\prec D^2 .
                                                      \label{eq:out}
\end{align}
The action on a pair is diagonal.
\end{lem}
\begin{proof}
A return at $hd$ requires $d$ to divide the homogeneous
resultant of $Q$ and $Q\circ\gamma$. Indeed the forms
have a common projective zero modulo $hd$. Apply the
resultant identity in a chart with one unit coordinate
at each prime power. When the resultant is nonzero
its size is polynomial in $X$, so all choices of one or
both moduli and returning points cost $X^{o(1)}$.
Through norm $U$ there are $O(U^2)$ matrices.
For zero resultant, irreducibility over $\Q$ and invariance
of the discriminant imply $Q\circ\gamma=\pm Q$.
Appendix~\ref{sec:bases} bounds their number by $\prec1$. Allow all
moduli in this case. With $i=1,2$ indices the count
through $U$ is $\prec U^2+D^i$. Sum with weight $1/U$
over dyadic shells up to $c_1D^i$.
\end{proof}

For the input let $\infty_d=[(1,0)^t]_d$ and let $\delta$
denote point mass. We need
\begin{equation}\label{eq:inf}
 \sum_{d\le D}\cR_{D,R}(\delta_{\infty_d})\prec (1+R)D
                    \qquad(D^{-1}\le R).
\end{equation}
A return for
$\gamma=\left(\begin{smallmatrix}a&b\\ c&d'\end{smallmatrix}\right)$
requires $d\mid c$. In $\norm{\gamma}_R\le U$ with
$bc\ne0$, each of $O(U^2)$ pairs $a,d'$ gives
$\prec1$ choices for $b,c,d$ by $bc=ad'-1$.
For $c=0$ we have $\ll 1+RU$ translations up to sign,
and allow all $d$. For $b=0,c\ne0$ there are
$\ll U/R$ matrices with $\prec1$ choices of $d$.
Summing with weight $1/U$ proves \eqref{eq:inf}.
The last case explains the lower bound on $R$.

\subsect{Proof of \eqref{eq:I}}
For $K\le X^{1-\eta/2}$ use $\abs{E_k}\prec1$
from ordinary counting with $f$, and sum over $k$
with a divisor bound. Hence take $K>X^{1-\eta/2}$
and put $D=X^{1/2-\eta}$. For a fixed $Q$ and a real basis
$g=(v,z)$ with $Q(v)>0$ set
\[
           k=Q(v),\qquad n=([v,z]_Q-B)/(2A).
\]
Choose $f_0$ smooth and compactly supported in $(1,4)$
with $\sum_{j\in\Z} f_0(t+j)=1$, by normalizing a bump.
For the contribution of this $Q$ on multiples of $d$
we sum over $\gamma\in\Gamma$ satisfying
\eqref{eq:finite} and $d\mid Q(v)$, with weight
\begin{equation}\label{eq:scaled}
 \xi_Q(v)\psi(k/K)\log k
       \left(f(n/X)-\frac Xk f_0(n/k)\right).
\end{equation}
Indeed, for each root modulo $k$ the second weight
sums over its lifts to $X/k$ after summing the partition
on bases. On the real group the integral of the difference
is zero. At fixed first column the remaining Haar measure
is proportional to $\dd n$, by invariance under
$z\mapsto z+t v$.

Use input $\delta_{\infty_d}$ and output $y_d$ in
\eqref{eq:kernel}. To impose \eqref{eq:finite} tensor
the action with left translation on the image of
$\Gamma$ modulo $2A$ up to sign, with input the identity
point and output the allowed set. Both conditions in
\eqref{eq:finite} are unchanged on replacing $(v,z)$ by
$(-v,-z)$. Tensoring changes the absolute return bounds by
a factor $\prec1$ since $A\prec1$.
In both terms the finite projection is the same, so the
integrals cancel.

The first summand has column lengths
$\asw\sqrt K,X/\sqrt K$ respectively, by the basis
bounds and $|[v,z]_Q|\asw X$. Its derivatives in these
scaled coordinates cost $\prec1$. The second has the
same properties with $X$ replaced by $K$, and an extra
factor $X/K$. In both cases $\xi_Q$ is smooth on the
relevant directions. For $Y=X,K$ we have
$Y/K\ge1/D$ for small $\eta$, by $K\le2X^{1.36}$.
Use $Z_1=Z_2=D$ in \eqref{eq:kernel}, pay the logarithms
and divisor weights in $\prec$, and sum by Cauchy over
$d\le D$ using \eqref{eq:out} and \eqref{eq:inf}. Summing also
over $Q$ gives
\[
 \sum_{d\le D}\tau(d)^h\abs{\sum_{d\mid k}h_K(k)E_k}
 \prec\sum_{Y\in\{X,K\}}\frac{X}{Y}\sqrt Y\,D
           (1+Y/D^2)^{1/4}(1+Y/K)^{1/2}
        \ll X^{1-\eta/4}.
\]
This gives \eqref{eq:I}.

\section{The Type II estimate}\label{sec:variance}

Here we prove the second part of Proposition~\ref{prop:input}
and the estimate used in \eqref{eq:switch}. More generally
take $M,N$ with $M\le X^{1-\eta}$, $MN\ge X^{1+\eta}$
and $MN^4\le X^{2-\eta}$ for some fixed $\eta>0$.
Both $M$ and $N$ then exceed fixed powers of $X$.
It suffices for \eqref{eq:II} to work without $h_K$ on
intervals. Indeed separate $h_K(ml)$ by Mellin inversion
on the imaginary axis at cost $O(\log X)$ and apply
summation by parts to $f$, at cost $\prec1$. Replacing
the count of integers in the reference by length costs
$\prec1$ in the complete sum. Rename the short variable $d\sm N$.
For any interval $\mathcal I\subset[X,2X]$ we prove
\begin{align}
 &\sum_{m\sm M,d\sm N}\alpha_m\beta_d
       \left(\sum_{\substack{n\in\mathcal I\\ md\mid F(n)}}1
       -\frac{\rho(md)}{md}|\mathcal I|_{\Z}\right)
   \prec \sqrt{MX}+XT^{1/8},
      \qquad T=\frac{MN^4}{X^2}.                     \label{eq:var}
\end{align}
Here $|\mathcal I|_{\Z}$ is the number of integers
in the interval. We have $J=X/M\gg1$, $J\le N$ and
$T\le X^{-\eta}$ for large $X$.
We will not need squarefreeness of $d$.

\subsect{The second test}
For each root $0\le r<m$ choose one basis $\gamma=(v,z)$
in \eqref{eq:basis} for $m,r$, with $\xi_Q(v)>0$.
Then $\norm{\gamma}\asw\sqrt M$ and $Q,\gamma$
recover $m,r$. Put $v_j=(Aj,1)^t$.
For $n=r+mj$ we have
\[
           md\mid F(n)\quad\Longleftrightarrow\quad
              Ad\mid Q(\gamma v_j).
\]
On every $\gamma\in\Gamma$ denote the indicator on
the right by $b_d(\gamma,j)$, put
\[
    c_d(\gamma)=d^{-1}\sum_{j\bmod d}b_d(\gamma,j),
       \qquad U_d(\gamma,j)=b_d(\gamma,j)-c_d(\gamma).
\]
The test is periodic of period $d$ with $\prec1$
solutions per period because the points $[v_j]_{Ad}$
are distinct for $j\bmod d$. On the chosen bases the
sum of $c_d$ over the roots $r\bmod m$ is $\rho(md)/d$
by the bijection $n=r+mj\bmod md$. This also works when
$d$ and $m$ share a prime. The number of indices $j$
in the interval differs from $|\mathcal I|_{\Z}/m$
by at most one. Thus subtracting $c_d$ for each index
accounts for the reference term up to an error
$\prec M$ after summing, since $c_d\prec1/d$.

Apply Cauchy's inequality over $m,r$. The intervals of
$j$ are contained in a common interval of length $O(J)$.
Each is a disjoint union of $O(\log X)$ blocks of a
fixed dyadic grid. After another Cauchy inequality we
may sum over all grid blocks. For each block $\cJ$ of
$H$ indices enlarge the positive second moment to
\begin{equation}\label{eq:moment}
       \sum_{\gamma\in\Gamma}\psi_0(\norm{\gamma}^2/M)
        \abs{\sum_{d\sm N}\beta_d
                \sum_{j\in\cJ}U_d(\gamma,j)}^2
\end{equation}
for each of the $\prec1$ choices of $Q$. Use a smooth
nonnegative $\psi_0$ equal to one on the required
range, supported at arguments $\asw1$ with derivatives
$\prec1$. Use the dyadic convention at the end of
Appendix~\ref{sec:bases}.

\subsect{The input returns}
For the uncentred sum of $b_d$ on $\cJ$ we have input
and output respectively
\[
    x_d=\sum_{j\in\cJ}\delta_{[v_j]_{Ad}},\qquad y_{Ad}.
\]
Put $Z=1+N/H$. Then
\begin{equation}\label{eq:inpair}
        \sum_{d,e\sm N}\cR_{Z^2,1}(x_d\otimes x_e)
                     \prec N^2 H^2 .
\end{equation}
Indeed, for $\norm{\gamma}\le U\ll Z^2$ count
\[
 d\mid D_\gamma(j,j'),\qquad e\mid D_\gamma(k,k'),
     \qquad D_\gamma(j,j')=\det(\gamma v_j,v_{j'}).
\]
If both determinants are nonzero this costs
$\prec U^2H^4$ by divisor bounds.

A zero determinant means $\gamma v_j=\pm v_{j'}$.
For each sign the matrices with this property are an
arithmetic progression with step of norm $|v_j||v_{j'}|$,
by completing the primitive vectors to bases and varying
the shear. Summing over $j,j'$ gives $\prec H^2+U$
possibilities. For matrices with lower left entry $c\ne0$
there is also a bound $O(U^2)$, since $cAj+d'=\pm1$
in the lower row allows at most two $j$ per matrix and
then $j'$ is fixed. The lesser bound is $\prec UH$,
as is the count of returns by translations up to sign.
Thus one zero and one nonzero cost $\prec NUH^3$.

With two zeros, $j=k$ forces $j'=k'$ so the preceding
single count suffices. For $j\ne k$ and $c\ne0$ we
have $|cA(j-k)|=2$. There are boundedly many lower rows
for each $j,k$, then $O(U)$ upper rows and the image
indices are determined. Translations also give $O(UH^2)$
choices before allowing both moduli freely.
In total the count is $\prec U^2H^4+N^2UH^2$.
Weight by $1/U$ and sum dyadically, using $ZH\ll N$,
to obtain \eqref{eq:inpair}.
\subsect{The finite average}
Expand \eqref{eq:moment} over $d,e$ and apply
\eqref{eq:kernel}. The projection gives the average
over reduction modulo $A[d,e]$, with $[d,e]$ denoting
the least common multiple. In that average one may
first multiply on the right by a shear of step $At$
and average over $t\bmod [d,e]$. This shifts every
$j$ by $t$ and leaves the centres unchanged.

Fix the matrix before that shift and put $g=(d,e)$.
Conditional on $t\bmod g$ the two lifts modulo $d,e$
are independent by the Chinese remainder theorem.
For one active residue $u\bmod d$ the conditional
expectation of its centred count on $\cJ$ is
\[
  \frac gd \left(\#\{j\in\cJ:j+t\equiv u\bmod g\}
                  -\frac Hg\right).
\]
Its modulus is at most $g/d$ and its mean absolute
value at most $2H/d$. Apply the latter estimate on
one side and the former on the other. The number of
active residues on each side is $\prec1$.
Summing gives $\prec H$, since
$\sum_{d,e\sm N}(d,e)/(de)\ll\log(2N)$ by summing
over common divisors. The real integral of the weight
in \eqref{eq:moment} is $\prec M$, by the Cartan
integration formula on $\SL_2(\R)$, or by integrating
over the first column and the possible shears as in
the matrix count. This gives $\prec MH$ in all.

\subsect{The discrepancy}
Write $\mathcal E_{00}$ for the discrepancy after summing
the product of two uncentred sums over $d,e$ with their
coefficients. Take $Z_1=Z^2$,
$Z_2=N^2$ and $Y=M$ in \eqref{eq:kernel}.
By Cauchy over $d,e$, \eqref{eq:out} and
\eqref{eq:inpair} give
\begin{equation}\label{eq:tensor}
       \mathcal E_{00}\prec \sqrt M\, N^2 H(1+M H^2/N^4)^{1/4}.
\end{equation}
For a centre replace $x_d$ in the input by
\[
       \frac Hd\sum_{j\bmod d}\delta_{[v_j]_{Ad}} .
\]
This has norm $H/\sqrt d$, and $\norm{x_d}_2\ll\sqrt H$
because $H\ll N$. With at least one centre take $Z_1=1$
and use \eqref{eq:basicR} with the tensor norm
$O(H^{3/2}/\sqrt N)$. Keep $Z_2=N^2$.
Each of these three discrepancies $\mathcal E$ satisfies
\[
      \mathcal E\prec \sqrt M\,N^{3/2} H^{3/2}(1+M/N^2)^{1/4},
\]
absorbed by \eqref{eq:tensor} since
$(H/N)^2(1+M/N^2)\ll1+M H^2/N^4$.

Sum over the grid blocks, of total length $O(J)$ at
each scale. Since $MJ=X$ and $MJ^2/N^4=1/T$, we
obtain for the sum $\mathcal M$ of the moments
\eqref{eq:moment}
\[
  \mathcal M\prec X+\sqrt M\,N^2 J(1+1/T)^{1/4}
        \ll X+M J^2 T^{1/4}.
\]
The initial Cauchy inequality costs $\prec\sqrt M$
outside its square root. This gives \eqref{eq:var}
and proves the required interval estimate.

\section{A moment estimate at a Farey cut}\label{sec:farey}

We prove the extensions in Proposition~\ref{prop:input}.
We give the details for varying coefficients of $F$,
following \cite[\S\S2--6]{Neighbors} and
\cite[\S\S5,7,8]{Arcs}. We use a smooth weight on
the free variable in Type~I. This allows a different
choice of order and moment from \cite{Arcs}.

\subsect{Poisson summation}
In either extension write the modulus as $md$ with
$m\sm M$, $d\asymp D$, $MD\asymp K$. Here $m$ is
the prescribed divisor in Type~I, with arbitrary
coefficients $\prec1$ by duality, or the shorter
factor in Type~II. In Type~I the support of $d$
comes from $h_K(md)$ alone. In Type~II there may
be arbitrary coefficients $\prec1$ on $d$ as well.
After removing the zero frequency, Poisson summation gives
\[
  E_{md}=\frac X{md}\sum_{0<|h|\le H}
    \widehat f(hX/(md))\sum_{\substack{r\bmod md\\md\mid F(r)}}
                    e(hr/(md))+O(X^{-100}),
 \qquad H=\lfloor X^{a_0+\epsilon}\rfloor ,
\]
where $e(t)=\exp(2\pi i t)$ and $\widehat f$ here
is the Fourier transform with phase $e(-tx)$.
Repeated integration by parts proves the truncation
for arbitrarily small fixed $\epsilon>0$. The profile in
$md/K$ after removal of $X/K$, including $h_K$, has
all fixed derivatives $\prec1$ uniformly in $h$, by
the same argument. In Type~II Mellin inversion separates
these profiles at cost $\prec1$, since the transforms
are $\prec(1+|\tau|)^{-2}$ on the imaginary axis.
The coefficient on $d$ then need not depend on $h$.
In Type~I we retain the smooth profile.

Normalize the sum over $h$ by $H^{-1/2}$ and the
sum over moduli by $1/K$. It suffices to save a
fixed power of $X$ over $H^{-1/2}$ in this normalized
sum, since the total outside factor is $X\sqrt H$.

\subsect{A direction for each lift}
Choose $0\le n_0<d$ with $d\mid F(n_0)$ and use
\eqref{eq:basis} for $d,n_0$. With $v=(t,u)^t$,
the representative condition on a basis satisfying
\eqref{eq:finite} in the support of $\xi_Q$ is
\begin{equation}\label{eq:chart}
        0\le n_0<d\qquad\Longleftrightarrow\qquad
                          0<z_2/u<A .
\end{equation}
Indeed, by \eqref{eq:orient} a disagreement would give
$|n_0|\prec1$ or $|n_0-d|\prec1$. Then $d$ would divide
a nonzero integer of size $\prec1$, whereas $D$ exceeds
a fixed power of $X$. The fraction is reduced.

Every lift is $r=n_0+di$ with $i\bmod m$. Since
$Q(z+Aiv)=AF(r)/d$, the lifts satisfying $md\mid F(r)$
correspond to $\xi\in Y_{Am}$ whose inverse image under
$\gamma$ is an affine point $(Ai:1)$. This description
is exact also for $(m,d)>1$. In the phase replace
$r/(md)$ by $i/m$. The cost after normalization is
$\prec H^{3/2}/M$, from $0\le n_0<d$ and the root
bound. For a point $Y\in\proj_{Am}$ set
\[
    L_m(h,Y)=
       \begin{cases}
           e(hy/(Am)) & Y=(y:1),\ A\mid y,\\
           0 & \text{otherwise}.
       \end{cases}
\]
We now sum $L_m(h,\gamma^{-1}\cdot\xi)$ over all
$\xi\in Y_{Am}$.

\subsect{The product of two matrix lists}
Choose an integer $R_1$ with $R_1$ and $\sqrt D/R_1$
both exceeding fixed powers of $X$. Take the two
neighbours $i/l<z_2/u<j_0/w$ among fractions in $[0,A]$
of denominator at most $R_1$. Here $u\asw\sqrt D$
and $u>R_1$. By the Farey neighbour rule
\[
      \gamma=g\delta,\qquad
      \delta=\begin{pmatrix}l&i\\w&j_0\end{pmatrix},
      \qquad lj_0-iw=1,\quad l+w>R_1 .
\]
The two entries of the bottom row of $g$ are positive.
Conversely this positivity puts the slope of the product
strictly between those neighbours, so the product recovers
the two factors.

Separate $l\le w$ and $l>w$, and take
$P\le\min(l,w)<2P$ on dyadic parts. We have families
$\cG,\cD_1$ of possible left and right matrices with
\begin{equation}\label{eq:families}
       |\cG|\prec G_0=D/(PR_1),\qquad
       |\cD_1|\prec P^2 .
\end{equation}
In fact the larger denominator is $>R_1/2$ and has
$O(P)$ possibilities. Each reduced ratio $l/w$ gives
$\prec1$ pairs of neighbours by the determinant equation
and $A\prec1$. For the bottom row $(x,y)$ of $g$,
$u=lx+wy$ and the top row is
$(tx/u+w/u,ty/u-l/u)$. Thus for $l\le w$ the columns
have lengths $\prec\sqrt D/P$ and $\prec\sqrt D/R_1$
respectively, in reverse order for $l>w$.
For each shorter bounded column $V$ there are
$\prec1+\sqrt D/(P|V|)$ possible other columns by the
determinant condition. Summation gives \eqref{eq:families}.

For $s=1,2$ and indices
$m_b\sm M,\ \xi_b\in Y_{Am_b},\ Y_b\in\proj_{Am_b}$
for $1\le b\le s$, let $\nu_s$ count matrices
$g\in\cG$ taking $\xi_b$ to $Y_b$ by $g^{-1}$ for
all $b$. With sums over the full indices,
\begin{equation}\label{eq:visits}
     \sum\nu_s\prec M^sG_0,\qquad
     \sum\nu_s^2\prec M^sG_0+G_0^2 .
\end{equation}
For the second bound a pair $g,g'$ in a collision
makes every $Am_b$ divide the homogeneous resultant of
$Q$ and $v\mapsto\det(v,g'g^{-1}v)$. For nonzero
resultant there are $\prec1$ choices, by divisor and
root bounds. If the resultant vanishes, $g'g^{-1}$
fixes a null line of $Q$ and hence both by conjugation.
Its determinant is one, so it preserves $Q$.
Appendix~\ref{sec:bases} gives $\prec1$ choices of
$g'$ for each $g$. This proves \eqref{eq:visits}.

\subsect{Complete moments}
For coefficients $a_{\delta,\mathbf h}$ of modulus
$\prec1$, allowed to depend on the $m_b,\xi_b$ but
independent of the $Y_b$, put
\[
 W_s=\frac{H^{-s/2}}{P^2}\sum_{\delta\in\cD_1}
      \sum_{0<|h_b|\le H}a_{\delta,\mathbf h}
         \prod_{b=1}^s L_{m_b}(h_b,\delta^{-1}\cdot Y_b).
\]
Conjugation on one coordinate is allowed.

\begin{lem}\label{lem:moment}
For $j=1,2$,
\begin{equation}\label{eq:complete}
 M^{-s}\sum |W_s|^{2j}\prec
    M^{s/2} H^{js}
      +M^s\sum_{v=1}^j P^{2v-4j} H^{s(j-v)} .
\end{equation}
\end{lem}

\begin{proof}
This is the bounded frequency form of
\cite[Lemma~7.1]{Arcs}. Fix a tuple of $2j$ right
matrices in the expansion. In one coordinate, at
a prime dividing $m=m_b$ exactly once, off the bad
primes, the affine action is
\[
          \delta^{-1}\cdot y
           =\frac{j_0y-i}{l-wy}
           =-\frac{j_0}w+\frac1{w(l-wy)} .
\]
Group frequencies at the same rational pole $l/w$
with signs for conjugation. If at least one signed
sum is nonzero, let $E$ be the product of $A$, the
$w$'s, the nonzero determinants $lw'-l'w$ and the
nonzero signed sums. It is nonzero and of polynomial
size. At $p\parallel m$, $p\nmid E$, the Chinese
remainder theorem scales all the frequencies by the
same unit. Equal rational poles have the same reduced
pair and distinct ones remain distinct. Thus the
phase over $\F_p$ has a simple pole. The Weil bound
for an additive rational phase gives $O_j(\sqrt p)$,
as in \cite[Lemma~7]{DM}. A simple pole rules out
a function of the form $h^p-h+\text{constant}$.
All excluded poles and the chart at infinity cost
$O_j(1)$. The divisibility condition at the output
only concerns primes dividing $A$.

Let $m_2$ be the product of the exact prime powers
in $m$ of exponent at least two, and $m_1$ the
product of the remaining primes dividing $E$.
At the other local factors use the size of the line.
The complete sum in $Y_b$ is $\prec\sqrt{m m_2m_1}$,
including the cost of the part from $A$. Summed over
$m,\xi_b$ it is
\[
   \prec M^{3/2}
      \sum_{\substack{u\le2M\\u\ {\rm powerful}}}u^{-1/2}
      \sum_{v\mid |E|}v^{-1/2}\prec M^{3/2},
\]
since there are $O(M/(m_1m_2))$ multiples, and a
powerful integer is a product of a square and a cube.
With the normalized frequency count the cost for
this coordinate is $\prec M^{3/2}H^j$.

When all signed sums vanish, each pole occurs at
least twice and a frequency per pole is determined.
With $v$ poles the cost, using the full line, is
$\prec M^2H^{j-v}$. There are $\prec P^{2v}$ such
matrix tuples by the multiplicity bound. For fixed
frequencies and $m_b,\xi_b$ the sums over the $Y_b$
separate, even if the moduli share primes. Remove
the coefficients by absolute values at this point.
For each matrix tuple the two coordinate bounds
can be combined by $(u+v')^s\ll_s u^s+(v')^s$,
with the second contribution zero unless all poles
can be repeated. Allow $\prec P^{4j}$ tuples for
the first term. Dividing by $M^s P^{4j}$ proves
\eqref{eq:complete}.
\end{proof}

\section{Two choices of order and three uses of a moment}\label{sec:orders}

H\"older's inequality gives
\[
   \sum\nu_s|W_s|\le
   (\sum\nu_s)^{1-1/j}(\sum\nu_s^2)^{1/(2j)}
                                     (\sum|W_s|^{2j})^{1/(2j)}
\]
with the first factor omitted for $j=1$.

\subsect{One arbitrary coefficient}
In Type~I use every representative with its weight.
Fix the classes of $g,\delta$ modulo $2A$, so that
\eqref{eq:finite} is determined. The chart
\eqref{eq:chart} is automatic. In the case $l\le w$,
writing $g_1,g_2$ for the columns, we have
\[
       \frac{g(l,w)^t}{\sqrt D}
        =\frac{P g_1}{\sqrt D}\frac lP
                       +\frac{R_1 g_2}{\sqrt D}\frac w{R_1}.
\]
The two scaled columns have entries $\prec1$. Interchange
the scales in the other case. The profile of
Appendix~\ref{sec:farey}, with $d=Q(g(l,w)^t)$,
times $\xi_Q(g(l,w)^t)$, is smooth in these four
scaled entries, with derivatives $\prec1$ since $d/D$
stays in a fixed positive compact interval on its
support. Extend by zero off the positive range and
use a smooth cutoff on a box of side $X^{o(1)}$
containing the scaled columns, equal to one on the
required family. Take a Fourier series after rescaling
the box to a fixed one. The coefficients have an
absolutely summable majorant of size $\prec1$ by
integration by parts, uniformly in $m,h,\delta$.
Each exponential depends only on $g$ and the Fourier
index. We need no extra sharp cutoff on $d$.

Thus after fixing a Fourier index and grouping by
$g^{-1}\cdot\xi$, the normalized contribution is
$\prec (P^2/K)\sum\nu_1|W_1|$ with the common Fourier
bound factored out. Use \eqref{eq:visits},
\eqref{eq:complete} and $MG_0P^2\asymp KP/R_1$.
Including the Fourier sum gives
\begin{equation}\label{eq:fareyI}
  \prec \frac P{R_1}
     \left\{(PR_1/D+M^{-1})
       \left(\sqrt M H^j+
                M\sum_{v=1}^j P^{2v-4j}H^{j-v}\right)
                                       \right\}^{1/(2j)} .
\end{equation}

\subsect{Two arbitrary coefficients}
For Type~II choose just one representative per $d,n_0$.
There are $\prec G_0P^2$ representatives on the part.
Cauchy's inequality removes the coefficient on $d$,
at cost $\prec G_0P^2$ in the square. Before expansion
enlarge the nonnegative sum of squares to
$\cG\times\cD_1$, using the unique factorization of
a representative in these lists. After expansion and
summation over $\delta$, the enlarged sum is bounded
by $\prec P^2\sum\nu_2|W_2|$, with the second coordinate
conjugated. The same inequalities now give, after taking
the square root and dividing by $K$,
\begin{equation}\label{eq:fareyII}
  \prec\frac P{R_1}
   \left\{(PR_1/D+M^{-2})
      \left(M H^{2j}+
               M^2\sum_{v=1}^j P^{2v-4j}H^{2(j-v)}\right)
                                       \right\}^{1/(4j)} .
\end{equation}

\subsect{The orders}
Use an integer $R_1$ comparable to the indicated
size. All comparisons below between powers of $X$
in the hypotheses on $M,D,H$ have fixed power margins.

For Type~I take $R_1^2\asymp M^{1/4}/H$ and suppose
\begin{equation}\label{eq:rangeI}
                   H^8<M,\qquad M^{3/4}H^3<D .
\end{equation}
For $P\ge H/R_1$ take $j=2$ in \eqref{eq:fareyI}.
Multiply the fourth power by $H^2$. The terms from
$\sqrt M H^2$ and $MP^{-4}$ are nondecreasing in $P$
and are bounded at $P=R_1$ by a constant times
\[
             \frac{M^{3/4}H^3}D+\frac{H^4}{\sqrt M}.
\]
For $MP^{-6}H$ the term with $PR_1/D$ is at most
a constant times the first of these since $PR_1\ge H$.
The remaining one is $H^3/(P^2R_1^4)\le H/R_1^2$.
All these terms save a power.

For $P<H/R_1$ take $j=1$. After squaring and
multiplying by $H$, the term $MP^{-2}$ costs
\[
       \frac{MHP}{R_1D}+\frac H{R_1^2}
       \le \frac{MH^2}{R_1^2D}+\frac H{R_1^2}.
\]
The term $\sqrt M H$ inside the brackets of
\eqref{eq:fareyI} is smaller since $P^2H\ll M^{1/4}$.
This proves the same saving. For $M=X^t$ the
additional range of Type~I starts at $t=1/2$, up to
a small overlap, with $a_0<1/16$ and
$7t/4+3a_0<1+a_0$ by \eqref{eq:extended}. These give
\eqref{eq:rangeI} for $\epsilon$ sufficiently small.

For Type~II take $R_1^2\asymp\sqrt M/H^2$, $j=2$ and
suppose
\begin{equation}\label{eq:rangeII}
                  H^8<M,\qquad M^{3/2}H^6<D .
\end{equation}
Multiply the eighth power of \eqref{eq:fareyII} by
$H^4$. All terms are nondecreasing in $P$. At $P=R_1$
the term with one pole is dominated by that with two,
since $R_1\gg H$. The result is
\[
                \prec M^{3/2}H^6/D+H^8/M .
\]
In the additional range $t$ starts at $(1-a_0)/3$,
again up to a small overlap, with $a_0<1/25$ and
$5t/2+6a_0<1+a_0$. These give \eqref{eq:rangeII}.

In both arguments the strict margins on the compact
interiors allow a small fixed overlap with the earlier
ranges by taking the parameter there sufficiently small.
They imply the size requirements on $R_1$ in
Appendix~\ref{sec:farey}. The replacement error
$H^{3/2}/M$ also saves a power against $H^{-1/2}$.
Summing the dyadic parts now proves the last assertion
of Proposition~\ref{prop:input}.

\Needspace{10\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature search, programming
and internal reviews of both versions. No part is claimed
to have been verified and understood by a human.
The proof uses the finite integer bounds in
Section~\ref{sec:certificate}. The two programs there
and \texttt{Triangle.lean} are available with version~2
at \doi{10.5281/zenodo.25675534} (all versions).
The Lean file proves selected algebraic and combinatorial
steps. The analytic estimates, the numerical integrations
and the main results have not been formalized here.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10.3pt}{12.5pt}\selectfont

\endgroup

\end{document}